\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs,needspace,upquote,etoolbox}
\usepackage{xcolor}

\makeatletter
\patchcmd{\@part}{\thepart\hspace{1em}}{\protect\numberline{\thepart}}{}{}
\makeatother

\definecolor{linkblue}{RGB}{23,56,99}
\usepackage[colorlinks=true,allcolors=linkblue,linktoc=all]{hyperref}
\usepackage[numbered,open,openlevel=1,depth=2]{bookmark}
\hypersetup{
  pdftitle={Riemannian metrics of negative sectional curvature on surface-by-surface bundles},
  pdfauthor={Mahan Mj and Harish Seshadri},
  pdfsubject={Cyclic quintics, surface group extensions and negative sectional curvature}
}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\AddToHook{env/theorem/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\Ball}{\mathbb B}
\newcommand{\OO}{\mathcal O}

\newcommand{\calH}{\mathcal H}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\PMod}{\operatorname{PMod}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\PU}{\operatorname{PU}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Qst}{Q_{\mathrm{st}}}
\newcommand{\V}{\mathcal V}
\newcommand{\Hor}{\mathcal H_{\pi}}
\newcommand{\cR}{\mathcal R}
\newcommand{\GM}{\mathcal D}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\rpart}{\operatorname{Re}}
\newcommand{\sff}{\mathrm{II}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\makeatletter
\renewcommand*\l@part[2]{%
  \addvspace{.65em}%
  \begingroup
    \bfseries\@dottedtocline{-1}{0pt}{2em}{#1}{#2}%
  \endgroup\nobreak}
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}
\makeatother

\newcommand{\codefont}{\fontsize{7.8}{8.4}\selectfont\setlength{\topsep}{4pt}}

\title{Riemannian metrics of negative sectional curvature\\
       on surface-by-surface bundles}
\author{
  Mahan Mj\\[4pt]
  {\small School of Mathematics}\\
  {\small Tata Institute of Fundamental Research}\\
  {\small Mumbai 400005, India}\\
  {\small mahan@math.tifr.res.in}  
  \and
  Harish Seshadri\\[4pt]
  {\small Department of Mathematics}\\
  {\small Indian Institute of Science}\\
  {\small Bangalore 560012, India}\\
  {\small harish@iisc.ac.in}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
\noindent
We construct a smooth bundle of closed surfaces of genus six over a closed
hyperbolic surface and a Riemannian metric of strictly negative sectional
curvature on its total space. In particular, the fundamental
group of the total space of the bundle is a word hyperbolic group.
\end{abstract}

\begingroup
  \setlength{\parskip}{3.5pt}
  \hypersetup{linkcolor=black}
  \tableofcontents
\endgroup

\clearpage
\section{Introduction}\label{intro}

It is a classical fact that the product of two closed manifolds cannot
admit a Riemannian metric with negative sectional curvature. It is a
longstanding question whether a bundle with fibre dimension at least $2$
can admit such a metric. In this paper we construct the first known
examples of such bundles.

Write $\Sigma_g$ for a closed
connected oriented surface of genus $g$ and $\Pi_g=\pi_1(\Sigma_g)$.

\begin{theorem}\label{main}
There are a closed oriented hyperbolic surface $B=\Sigma_b$, $b\ge2$,
and a~smooth~bundle
\[
       \Sigma_6\longrightarrow M^4\xrightarrow{\ \pi\ } B
\]
with the following~properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each fibre is a cyclic cover of the sphere of degree five, totally
ramified over five distinct labelled points. A choice of generator of
the deck group on each fibre gives a diffeomorphism $T$ of $M$ of order five.
\item The total space $M$ admits a smooth $T$-invariant Riemannian metric
of strictly negative sectional curvature.
\item The group $\pi_1(M)$ is word hyperbolic. The monodromy of the closed
fibres and the monodromy of the five marked points on the sphere are both
faithful and have convex cocompact~image.
\end{enumerate}
\end{theorem}

For each fibre $F$ let $r_F:F\to\PP^1$ denote its branched covering.
The term \emph{deck transformation} refers to this covering. The map $T$
preserves each fibre and satisfies $r_F\circ T|_F=r_F$. Away from the five ramification
points, $T|_F$ cycles the sheets of $r_F$. It fixes the ramification
points, which trace out five disjoint sections of $\pi$.

\subsection{Monodromy and the group extension}
Let $S_{0,5}$ be the sphere with five marked points. We write $\Mod(S)$
for the group of isotopy classes of orientation-preserving homeomorphisms
of a surface $S$ preserving its marked set. Its subgroup $\PMod(S)$ fixes
each point of that set. Transport along loops in $B$ gives the two
monodromy~representations
\[
 \rho_0:\Pi_b\longrightarrow\PMod(S_{0,5}),\qquad
 \rho:\Pi_b\longrightarrow\Mod(\Sigma_6).
\]
For $\rho$ we forget the ramification points. A key step is to control
word length in the mapping class group of this \emph{closed} surface.

Since the universal cover of $B$ is a disk, the homotopy sequence of the
bundle gives
\begin{equation}\label{extension}
  1\longrightarrow\Pi_6\longrightarrow\pi_1(M)
    \longrightarrow\Pi_b\longrightarrow 1 .
\end{equation}
We call an extension of one closed surface group by another a \emph{surface-by-surface group}.
A finitely generated group is \emph{word hyperbolic}, or \emph{Gromov
hyperbolic}, if in a Cayley graph for a finite generating set each side
of every geodesic triangle lies within a fixed distance of the other two
sides. A subgroup of a mapping class group is \emph{convex cocompact} if
an orbit in Teichm\"uller space, the space of marked conformal structures,
is quasiconvex for the Teichm\"uller metric. This means that geodesic
segments with endpoints in the orbit stay within a uniform distance of
the orbit \cite[Theorem~1.1]{FMo}.

\subsection{Historical background}
Farb and Mosher asked whether a convex cocompact subgroup could be
isomorphic to a closed surface group and whether the associated extension
would be word hyperbolic \cite[Questions~1.7--1.9]{FMo}. For a closed
fibre of genus at least two, their work and Hamenst\"adt's identify word
hyperbolicity of the natural extension with convex cocompactness of the
subgroup \cite[Theorem~1.2]{FMo}, \cite[Theorem, p.~3]{Ham}. Reid
formulated the existence question directly in terms of an exact sequence
such as \eqref{extension} \cite[Question~4.7]{Reid}.

The obstruction from a preserved curve suggests studying subgroups all
of whose nonidentity elements are pseudo-Anosov. Such subgroups are
called \emph{purely pseudo-Anosov}. A pseudo-Anosov mapping class has a representative preserving two transverse measured foliations,
stretching one transverse measure by a factor greater than one and
contracting the other by the reciprocal factor. The foliations may have
isolated singularities where several leaf segments, called prongs, meet.
By the Nielsen--Thurston classification, an infinite-order mapping class
is pseudo-Anosov if no positive power preserves an essential simple closed
curve \cite[Ch.~13]{FM}, \cite[Theorem~3.4]{JT}. On a marked surface
we exclude curves bounding disks with at most one marked point.

Leininger and Reid constructed closed surface subgroups for which the
exceptions to the pseudo-Anosov condition are confined to one conjugacy
class up to powers \cite[Corollary~1.2]{LR}. Kent and Leininger used the
figure-eight knot complement to construct purely pseudo-Anosov surface
subgroups and bundles with no $\Z^2$ in their fundamental groups
\cite[Theorems~1--3]{KL}. Such bundles are called \emph{atoroidal}.
In a recent preprint, Peng gives a proof of convex cocompactness for
surface subgroups arising from that construction
\cite[Theorems~A and~B]{Peng}. We were informed by the authors that Webb-Wright and Kent-Leininger-Russell have constructed further closely related examples.

Lafont, Miller and Ruffoni distinguish three questions for an atoroidal
bundle \cite[Question~1.2]{LMR}. Is its fundamental group word hyperbolic?
Does the total space admit a metric of strictly negative sectional
curvature? Can the curvature be constant and negative? We give a single
example satisfying the first two conditions. Our construction allows the
curvature to vary and makes no assertion about the third question.

\subsection{The choice of family}
We follow a proposal of Agol recorded by Reid
\cite[\S4.3, Question~4.9]{Reid}, also discussed in \cite[\S1]{KL}.
The space of five distinct points of the sphere, up to projective
transformations, admits a compactification in which pairs of points
may collide. Deligne and Mostow describe this geometry using periods
\cite[\S\S3--4, 9--10]{DM}. Thurston describes the corresponding
geometry in terms of flat metrics on the sphere with prescribed cone
angles \cite[Theorem~0.2]{Th}. In the case at hand the compactification
is a quotient of a complex ball of dimension two. Agol proposed finding
a hyperbolic plane whose quotient is compact and avoids the collision
locus, and then taking branched covers.

The same choice of plane also has a differential-geometric consequence.
On a suitable normalization, the periods of the fibre differential
satisfy a second-order equation along every base geodesic. This is the
input to the metric construction. In particular, the proof of
Theorem~\ref{main}(ii) uses the family constructed in Part~\ref{part1}
but is independent of its group-theoretic conclusion.

\section{Outline of the proof}\label{outline}

\subsection{From five points to a surface bundle}
Start with five distinct points on the sphere. In a coordinate in which
all five values $a_j$ are finite, take the smooth projective curve and
holomorphic differential
\[
 F_{\mathbf a}:\quad y^5=\prod_{j=1}^5(x-a_j),
 \qquad \omega=\frac{dx}{y^2}.
\]
This is a \emph{cyclic quintic}. The equation has degree five, and
projection to $x$ is a cyclic branched cover of degree five. At a branch point a coordinate $w$
satisfies $x-a_j=w^5$ and $y$ is $w$ times a nonvanishing holomorphic
function. Thus $\omega$ has a double zero there. The five branch points
give Euler characteristic $10-5\cdot4=-10$, hence genus six. The map
$T(x,y)=(x,\zeta y)$, with $\zeta=e^{2\pi i/5}$, multiplies $\omega$
under pullback by $q=\zeta^{-2}$.

The integrals of $\omega$ over closed curves are its \emph{periods}.
By transporting the curves as the branch values move, we can compare
periods on nearby fibres. The class $[\omega]$ belongs to the
$q$-eigenspace $E$ of $T^*$ on complex first cohomology. This space has
dimension three. The integral pairing on $E$, scaled so that
$[\omega]$ has negative square, gives a Hermitian form $h$ with one
negative and two positive directions. Its negative complex lines form a ball $\Ball$. Projectivizing
the period vector removes the scalar ambiguity in the choice of
$\omega$.

Sections~\ref{inputs}--\ref{uniform} identify the space $Q$ of ordered
quintuples of distinct points modulo projective transformations with the smooth
configuration locus in a quotient of $\Ball$. The inverse images of
collisions lie in certain complex geodesic disks, called \emph{mirrors}.
We choose coordinates in which each of these disks is orthogonal to a
vector $r$ with entries in $\Z[\zeta]$ and Hermitian square $h(r,r)=1$.
We call the disks obtained from all such vectors \emph{root mirrors}.
The local reason is visible in the integral between two points separated
by $\delta$. Rescaling the integration path gives a factor
$\delta^{1-2/5-2/5}=\delta^{1/5}$. Going once around the collision
rotates this coordinate by a fifth root of unity and fixes the collision
disk pointwise.

We need a real hyperbolic plane $P$ in $\Ball$ satisfying two conditions.
We want a group of period transformations preserving $P$ and acting
cocompactly on it, meaning that the quotient is compact. The plane must also avoid every collision mirror,
so that all the fibres are smooth. Passing to a smaller subgroup cannot
remove an intersection. In Section~\ref{arith} we specify $P$ as the
fixed plane of a conjugate-linear involution. Eighteen isometries with
entries in $\Z[\zeta]$ give a compact polygon meeting every orbit of
the group they generate. Any root mirror meeting this polygon has an integral normal
vector whose coordinates are bounded in both complex embeddings of the
field $\mathbb Q(\zeta)$, up to conjugation. This reduces the verification to
a finite calculation in Appendix~\ref{certificate}.

After taking a subgroup $\Delta$ of finite index as in
Section~\ref{argument}, we obtain a closed surface $B=P/\Delta$ and
a map $j:B\to Q$. Pulling the family back by $j$ gives $M$. The rest
of the proof uses the plane in two ways.

\subsection{Displacement in the plane and monodromy}
A loop representing $\gamma\in\Delta$ moves a marked period line by
the isometry $\gamma$. The same transformation is induced on projective
cohomology by transport of the closed fibre. This identity,
\eqref{identity}, first proves faithfulness.

Suppose a positive power of a nonidentity element preserves an essential
simple closed curve on the marked sphere. It commutes with the Dehn twist about that curve, the mapping
class obtained by twisting an annulus once around its core. On periods
the twist acts by a reflection. Commutation forces the power to preserve
the mirror of that reflection. On $P$ the power acts by a translation along a geodesic.
Its linear representative has just one eigenline on which the Hermitian
form is positive. It is the normal
to its axis. The mirror would therefore contain the axis, contrary to
the choice of $P$. This proves the pseudo-Anosov property on the
sphere. The lifted foliations have at least five prongs above
each marked point, so the lifted mapping class remains pseudo-Anosov
on the closed surface.

There is a separate issue of uniformity. A subgroup is
\emph{undistorted} if the inclusion preserves word distances up to
fixed multiplicative and additive constants. Since $B$ is compact,
displacement in $P$ controls word length in $\Delta$. The hyperboloid
distance formula then bounds that displacement by a constant plus the
logarithm of the norm of the action on cohomology. Each generator of
the full mapping class group acts on the full cohomology with bounded
norm, even when it moves $E$. This gives undistortion in the ambient
mapping class group. The theorem of Bestvina, Bromberg, Kent and
Leininger \cite{BBKL} now gives convex cocompactness, and the extension
theorem \cite{Ham} gives word hyperbolicity.

\subsection{The equation for the periods and the local metric}
Represent $P$ by one sheet of the unit hyperboloid in a real vector
space with a form of signature $(-,+,+)$. On a base disk multiply
$\omega$ by a scalar depending on the base point to obtain a form
$\alpha$ whose class
$p=[\alpha]$ equals the position vector of the hyperboloid. The
normalized forms $\alpha$ differ by constant factors of modulus one
on overlaps. Along a unit-speed geodesic with parameter $s$,
\[
                            p''(s)=p(s)
\]
in cohomology coordinates obtained by transport. Sections~\ref{input}
and~\ref{criterion} formulate this identity intrinsically and isolate
the hypotheses needed for a general metric construction.

Away from a zero of $\alpha$, integration gives a flat coordinate $z$
on the fibre with $d_Fz=\alpha$, where $d_F$ means differentiation
along the fibre. The local term $|z|^2ds^2$ would contribute
$-\frac12\Hess_z|z|^2$ to the leading curvature in planes containing
the base direction and a fibre direction. This is negative definite.
But the origin of $z$ may be translated by a function of $s$, so the
term alone does not define a tensor on the bundle.

To differentiate the forms, choose a smooth identification of fibres
along the geodesic. The equation for $p$ says precisely that $\ddot\alpha-\alpha$ is exact
in the fibre variables. Starting with a primitive of this difference,
we solve two further equations on each fibre. They give the cross terms
and horizontal terms of a global symmetric tensor $G_0$. Its restriction
over the geodesic has the local~expression
\[
            |dz|^2+2\,d\ell\odot ds+|z|^2ds^2 ,
\]
where $\ell$ is real, the differentials are now full differentials and
$\odot$ denotes the symmetric tensor product. The derivatives of $\ell$
cancel in the leading mixed curvature. The cancellation also removes
a term with three vertical arguments that would otherwise grow in the
rescaled curvature tensor. Sections~\ref{prim} and~\ref{normal} construct
$G_0$, and Section~\ref{curv} verifies both cancellations.

\subsection{Smoothing the metric and the potential}
Near a double zero we can write $\alpha=d_F(\xi^3)$. In the polar
variables $r=|\xi|^3$ and $\theta=\arg\xi$, the fibre tensor becomes
$dr^2+9r^2d\theta^2$. We replace a neighbourhood of the cone point by
a smooth rotationally symmetric disk with metric
$m=d\rho^2+F(\rho)^2d\theta^2$. Its profile has $1\le F'\le3$ and
$F''\ge0$. At the same time we replace the potential $r^2/2$ by
$\Phi$ satisfying $\Phi'=F/3$. The two eigenvalues of its Hessian
are then both $F'/3\ge1/3$. This keeps the mixed curvatures under
control through the centre and the boundary of every disk.

Write $G_*$ for the smoothed tensor and $m$ for its fibre metric,
extended by zero on a chosen complement of the tangent spaces to
the fibres. Vectors tangent to a fibre are called vertical, and those
in this complement are called horizontal. We add a multiple of the
base metric and make a small conformal correction on each
fibre. For the base metric $h_B$ of curvature $-1$ the formula is
\[
        G_t=t^2\pi^*h_B+G_*+(e^{2\psi/t^2}-1)m .
\]
The function $\psi$ is chosen before $t$. The reason for the exponent
$t^{-2}$ is that the horizontal and mixed curvatures have this order,
whereas the Gaussian curvature $K$ of $m$ vanishes outside the smoothed
disks.

\Needspace{7\baselineskip}
\subsection{Why the estimate holds for every plane}
A plane spanned by a vertical vector and a horizontal vector is called
a mixed plane. Even if all vertical, horizontal and mixed planes have
negative curvature, a general plane can have positive curvature because
of the cross terms in the curvature tensor. We now explain how the
conformal correction controls these terms.

Take a vertical frame orthonormal for $m$ and the lifts of a base
orthonormal frame divided by $t$. A plane with spanning vectors $U,W$
is represented by their exterior product $\sigma=U\wedge W$.
In this frame write $u,w$ for its vertical and horizontal area
coefficients and $L$ for the $2\times2$ matrix of its four mixed
coefficients. The identity $\sigma\wedge\sigma=0$ becomes
$\det L=uw$. Normalize the coefficients to have sum of squares one.

Multiplying the numerator of the sectional curvature by $t^2$, the
calculation in Sections~\ref{curv} and~\ref{conclusion} gives
\[
   \bigl(t^2K+2\psi K-\Delta_m\psi+b_0\bigr)u^2
       -\Lambda |L|^2-w^2+3z_0uw+O(t^{-1}).
\]
Here $|L|^2$ is the sum of the squares of its entries, $\Lambda\ge1/3$
in the quintic example, and $b_0,z_0$ are bounded coefficients independent
of $\psi$. The factor three has a geometric origin. Testing mixed planes
determines the quadratic form on matrices $L$ up to a multiple of
$\det L$. The first Bianchi identity fixes that multiple as $z_0$.
Thus $z_0\det L$ adds to the term $2z_0uw$ coupling the two area~coefficients.

The inequality
$3|z_0uw|\le w^2/2+9z_0^2u^2/2$
shows exactly how much negativity the vertical term must supply.
Choose $C>1+\|b_0\|_\infty+\tfrac92\|z_0\|_\infty^2$. Let $\bar K$
be the average of $K$ on the fibre with respect to its area form.
By Gauss--Bonnet, $\bar K<0$. With the convention
$\Delta_m=\diver_m\grad_m$, choose $\psi$ to solve
\[
             \Delta_m\psi=C(1-K/\bar K)
\]
with zero mean on each fibre. This is possible because the right side
has integral zero.
The coefficient of $u^2$ becomes
\[
             (t^2+2\psi+C/\bar K)K-C+b_0 .
\]
For sufficiently large $t$ the factor multiplying $K$ is nonnegative
everywhere. As $K\le0$, this bounds the coefficient above by $-C+b_0$
even at the boundary of a smoothed disk, where $K$ tends to zero.
The resulting strictly negative bound absorbs the uniform $O(t^{-1})$
error. This order of choices is important. First the geometry of the
smoothed tensor fixes the bounds on $b_0$ and $z_0$, then we choose
$C$ and solve for $\psi$, and finally we take $t$ large.

\clearpage
\part[A hyperbolic surface-by-surface group from cyclic quintics]
     {A hyperbolic surface-by-surface group\\from cyclic quintics}\label{part1}

\section{The period ball and the real plane}\label{inputs}
The family of curves determines a group of isometries of a ball.
Our construction of the base uses a second group, preserving a real
plane in the same ball. The two groups must be compared in the same
integral coordinates. We first specify these coordinates and state
the two propositions that make the comparison possible.

\subsection{The Hermitian form and its mirrors}
Put $\zeta=e^{2\pi i/5}$, $\OO=\Z[\zeta]$, $\lambda=\zeta+\zeta^{-1}=(\sqrt5-1)/2$,
and set
\[
 D=\diag(-\lambda,1,1),\qquad h(x,y)=\bar x^{\,t}Dy,\qquad
 \Ball=\{[x]\in\PP^2(\C):h(x,x)<0\}.
\]
Here $[x]$ is the complex line spanned by $x$. The coordinates
$(x_1,x_2)/(\sqrt{\lambda}\,x_0)$ identify $\Ball$ with the open unit ball
in $\C^2$. Write $\PU(h)$ for the group of linear isometries of $h$ modulo
scalar isometries. Let $U\subset\PU(h)$ be the projective image of the matrices in
$\mathrm{GL}_3(\OO)$ preserving $h$. We call an $r\in\OO^3$
with $h(r,r)=1$ a \emph{root}. Write
\[
 H_r=\{[x]\in\Ball:h(r,x)=0\}, \qquad \calH=\bigcup_{r\ {\rm root}}H_r .
\]
The disk $H_r$ is called a mirror. A complex reflection with this mirror
acts trivially on $r^\perp$ and multiplies $r$ by a nontrivial unit scalar,
up to projective equivalence. Its fixed set in $\Ball$ is exactly~$H_r$.

\begin{proposition}[The real plane]\label{plane}
There is a real form $V\subset\C^3$, with $\C^3=V\oplus iV$ and
$h|_V$ real of signature $(-,+,+)$, such that the plane
$P=\{[x]:x\in V,\ h(x,x)<0\}$ misses $\calH$.
A subgroup $L<U$ acts properly discontinuously and cocompactly on $P$, and each of
its elements has a unitary representative preserving $V$.
\end{proposition}

The direct sum in Proposition~\ref{plane} is a direct sum of real
vector spaces. The involution $v+iw\mapsto v-iw$ for $v,w\in V$
is conjugate-linear and carries $h$ to its complex conjugate. We call
such an involution an \emph{antiunitary conjugation}. The lines it fixes
in the ball are exactly those with a representative in $V$.
We normalize the ball metric by the tangent norm
$\|v\|^2=h(v,v)$ at $[x]$, with $h(x,x)=-1$ and tangent vectors represented
in $x^\perp$. This is independent of the phase and invariant under the
unitary group. The conjugation is an isometry, so its fixed plane $P$
is totally geodesic by uniqueness of geodesics with given initial data.

Choose one sheet of $h(x,x)=-1$ in $V$. Each line of $P$ meets it once.
For points $x,y$ on this sheet the induced metric is the hyperboloid
metric of curvature $-1$, with
\begin{equation}\label{distance}
                   \cosh d_P([x],[y])=-h(x,y).
\end{equation}
Indeed a unit tangent vector $v$ at $x$ determines the geodesic
$x\cosh s+v\sinh s$. Its acceleration is normal to the sheet, and
every other point of the sheet lies on such a geodesic. In geodesic
polar coordinates the metric is $ds^2+\sinh^2s\,d\theta^2$.

\subsection{The two embeddings of the coefficient ring}\label{places}
We will use proper discontinuity of the $U$-action both for the
uniformization and for the construction of $P$. Here is a direct proof.
Up to complex conjugation there are two embeddings of $\mathbb Q(\zeta)$
in $\C$. One is the given embedding and the other is
$\sigma(\zeta)=\zeta^2$.
As $\lambda^\sigma=-1/\lambda$, the conjugate form
$D^\sigma=\diag(1/\lambda,1,1)$ is positive definite.
Thus the conjugate matrices of our integral isometries form a bounded set.
In the first embedding, matrices taking a point of a fixed compact subset
of $\Ball$ back into that set are bounded too. Indeed, complete unit negative
representatives to $h$-orthonormal frames. Over a compact set the frames
form a compact family, since the freedom is a phase and a unitary change
on a positive two-plane. The two embeddings together take $\OO$ to a lattice
in $\C^2$ (the four powers $1,\zeta,\zeta^2,\zeta^3$ give a real basis by the Vandermonde determinant for the two embeddings and their conjugates). Thus only finitely many
matrices occur, proving proper discontinuity. This is the arithmetic unitary
group over $\mathbb Q(\sqrt5)$ obtained from $\mathbb Q(\zeta)$ with
complex conjugation. Its other real factor is compact. We deduce that
$U$ is a cocompact lattice directly from the period map in
Section~\ref{uniform}.

\subsection{The family}
Let $Q$ be the space of five ordered distinct points of $\PP^1$ modulo
projective transformations, and let $\Qst$ allow double points but no
triple points. Each parameter in $Q$ specifies a cyclic cover of the \emph{sphere}
branched at its five marked points. With all branch points finite its equation is
\[
 F_{\mathbf a}:\quad y^5=\prod_{j=1}^5(x-a_j),\qquad
 T(x,y)=(x,\zeta y),\qquad \omega=\frac{dx}{y^2}.
\]
We use the smooth projective curve. A meridian is a small positively oriented circuit about one
branch value, joined to a base point by an access path. It cycles all five sheets, so the cover is connected.
At a branch
value all five sheets come together at a single point of local degree
five. This is total ramification. There is no ramification elsewhere,
so the Riemann--Hurwitz formula \cite[Ch.~7]{FM} gives $\chi(F_{\mathbf a})=5\cdot2-5\cdot4=-10$.
Put $q=\zeta^{-2}$ and
$E=\{\beta\in H^1(F_{\mathbf a};\C):T^*\beta=q\beta\}$ at a fixed parameter.
Then $[\omega]\in E$ since $T^*\omega=q\omega$.

As the points move, identify nearby cohomology groups by topological
transport. Such an identification with a fixed vector space is called
a \emph{flat marking}. The coordinates of $[\omega]$ in this fixed vector space are its
periods in a flat marking. Their projective class is a line, independent of
scaling $\omega$. Continuing the marking around a loop changes this line
by projective monodromy.

Write $\Gamma$ for the image of the resulting projective monodromy of
$\pi_1(Q)$. The following proposition also describes the action of
mapping classes. A lift of a homeomorphism $f$ of the marked sphere is a homeomorphism
$\widehat f$ of the fibre with $r_F\circ\widehat f=f\circ r_F$.
\begin{proposition}[The period representation]\label{period}
In suitable coordinates on $E\simeq\C^3$ the period line of $\omega$ belongs to
$\Ball$. There is a projective representation
$\Theta:\PMod(S_{0,5})\to U$ with the following~properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a lift $\widehat f$ of a pure mapping class $f$ to the cyclic cover,
$\Theta(f)=[(\widehat f^{-1})^*|_E]$. The linear map here preserves $h$.
\item The image under $\Theta$ of every Dehn twist about an essential
simple closed curve is a reflection of order five in a root mirror.
\item The group $\Gamma$ has
finite index in $U$. There is a quotient map $\varpi:\Ball\to\Qst$ with
fibres the $\Gamma$-orbits, with $\varpi^{-1}(\Qst\setminus Q)\subset\calH$.
The restriction $\varpi^{-1}(Q)\to Q$ is the connected regular covering
corresponding to the kernel of projective period monodromy. Its deck
group is $\Gamma$.
\end{enumerate}
\end{proposition}

The inclusion in (iii) suffices. Avoiding all the root mirrors guarantees
that the image in $\Qst$ has five distinct points. No converse is needed.
We prove Proposition~\ref{period} in the next two sections, then construct
the plane in Section~\ref{arith}.

\section{The cyclic cover and the integral period coordinates}\label{periods}
We prove parts (i) and (ii) of Proposition~\ref{period}. On the complement of the five
branch points the covering is specified by the homomorphism to $\Z/5$
sending every positive meridian to $1$. Every orientation-preserving
homeomorphism permuting the points preserves this character, hence lifts,
and its lifts commute with $T$. They extend over total ramification and
differ by powers of $T$. Isotopies lift as well. As $T^*$ acts by $q$ on
$E$, inverse pullback defines an unambiguous \emph{projective}
representation, even for the full group allowing permutations.
For the general relation between liftable mapping classes and the
quotient by the deck group, see Margalit and Winarski
\cite[Theorem~2.1 and Proposition~3.1]{MW}. In this case the character
calculation already removes the ambiguity on projective cohomology.

\subsection{A three-dimensional space of periods}
Choose a point off the branch set, a starting sheet and five paths (a \emph{fan})
from that point to the branch values, disjoint except at the start. Order
them so the corresponding positive meridians have product one. Represent
a class in $E$ by a closed form $\beta$ satisfying $T^*\beta=q\beta$. Starting with
any closed representative $\beta_0$, use
$\beta=\frac15\sum_{\ell=0}^4q^{-\ell}(T^\ell)^*\beta_0$.

Let $w_j$ be the integral on the $j$-th lifted path. A based meridian has
integral $(1-q)w_j$, by returning on the next sheet. Since the product of the meridians is null-homotopic, its integral is
$(1-q)\sum_{j=1}^5 q^{j-1}w_j=0$. Substituting
$p_i=w_{i+1}-w_i$ and $w_j=w_1+\sum_{i<j}p_i$, the term involving $w_1$ disappears.
Consequently the differences $p_j$
lie in
\[
          W=\left\{p\in\C^4:\ \sum_{j=1}^4(1-q^j)p_j=0\right\}.
\]
If $\beta$ is exact, the same averaging applied to a primitive
produces a function $u$ with $du=\beta$ and $T^*u=qu$.
It vanishes at every ramification point since $q\ne1$.
Thus the differences depend only on the class. Conversely, if all $w_j=c$,
a based loop of sheet change $T^l$ has integral $(1-q^l)c$. This follows
by concatenating the meridians and their inverses. Every closed lift
therefore has zero period. Loops upstairs can be moved off the finite
ramification set, so the class is zero. This proves $E\hookrightarrow W$.

The equation for $W$ leaves three dimensions. To see that the upper
bound is attained, consider the three differentials
\[
          \frac{dx}{y^2},\qquad \overline{\frac{dx}{y^3}},\qquad
                      \overline{\frac{x\,dx}{y^3}}.
\]
Their characters are all $q$, since $\overline{\zeta^{-3}}=\zeta^{-2}$.
Regularity follows from $x-a_j=w^5$ at a branch value and from the
simple pole of $y$ on each sheet at infinity. Independence follows from the pairing
$J(\beta,\eta)=\tfrac i2\int_F\eta\wedge\bar\beta$, positive on the first
line and negative definite on the span of the last two, with zero cross
terms. Thus $E\simeq W$, and the holomorphic eigenline is generated by $\omega$.

\subsection{Half twists}
A half twist interchanges two adjacent branch values inside a disk
containing no other branch value. Choose the direction in which the
induced change of the fan replaces
\[
          (w_i,w_{i+1})\quad\hbox{by}\quad
          ((1-q)w_i+qw_{i+1},\,w_i).
\]
The first new path goes round the old meridian $i$ and then follows the
next path on the changed sheet. The second is the old $i$-th path.
The opposite convention inverts the matrix. In differences the formula is
\begin{equation}\label{braid}
 R_i(p)=p-(1+q)p_i r_i,\qquad
 (r_i)_i=1,\quad (r_i)_{i-1}=-\frac q{1+q},\quad
 (r_i)_{i+1}=-\frac1{1+q},
\end{equation}
omitting entries outside $1,\ldots,4$ and setting other entries to zero.
The $r_i$ satisfy the equation defining $W$.

These moves generate the projective action. We recall the braid
description \cite[Ch.~9]{FM}. An orientation-preserving
homeomorphism of the sphere is isotopic to the identity when the points
are forgotten. The paths of the five points in such an isotopy give a
spherical braid. After a smooth perturbation choose an affine chart missing
a point outside their paths. A generic real projection writes the braid
as consecutive interchanges, since the regions with a fixed strict order
of real parts are convex. Use a standard fan for this ordering. Choosing a different lift multiplies the matrix by a power of $q$.

\subsection{The integral lattice and the sign of the pairing}
Define a Hermitian form $H$ on $W$ by $H(r_i,p)=p_i$ (linear in $p$).
Indeed, the matrix with columns $r_i$ is Hermitian, and its leading
three-by-three block has determinant
\[
                  1-\frac2{|1+q|^2}=1-\frac2{\lambda^2}=-\lambda^{-3}.
\]
Thus $r_1,r_2,r_3$ are a basis of $W$. Their Gram matrix is that block, and
the fourth identity follows by Hermitian symmetry after testing it
on these three basis vectors.
Since $\lambda$ and $1+q$ are units (use $|1+q|^2=\lambda^2$), $r_4$ lies
in the $\OO$-span of the first three vectors. Indeed, its first three
coordinates lie in $\OO$ and the determinant just computed is a unit. Each $R_i$ acts by $-q$ on
$r_i$ and fixes its orthogonal complement. Hence it preserves $H$ and
this integral lattice.

Set $u=r_2-H(r_1,r_2)r_1-H(r_3,r_2)r_3$. As $r_1,r_3$ are orthonormal,
$H(u,u)=1-2/\lambda^2$. The basis $(\lambda^2 u,r_1,r_3)$ is unimodular
and its Gram matrix is exactly $D$. Here the first diagonal entry is
$\lambda^4(-\lambda^{-3})=-\lambda$. Compare the diagonal model
in \cite[Theorem~7.1]{GF}.

Since the half twists are induced by orientation-preserving
homeomorphisms of the cover, they preserve the integral pairing $J$.
The endomorphism $A$ given by $J(v,w)=H(v,Aw)$ commutes with the interchanges,
so it preserves the $(-q)$-eigenline $\C r_i$ of each $R_i$. Write
$Ar_i=a_ir_i$. For adjacent indices $i,j$, the coefficient of $r_i$ in
$R_i r_j-r_j$ is nonzero. Comparing $A R_i r_j$ with $R_i A r_j$ gives
$a_i=a_j$. Thus $A$ is a scalar. The scalar is real by Hermitian symmetry
and negative by the signatures. In our chosen coordinates we obtain
\begin{equation}\label{pairing}
           J(v,w)=\frac i2\int_F w\wedge\bar v=-\kappa h(v,w)
                         \qquad(v,w\in E),\quad \kappa>0 .
\end{equation}
Here $F$ is the marked fibre and the integrand uses closed representatives.
The line of $\omega$ is therefore negative for $h$. The linear
representatives preserve $h$, including those obtained by changing the
lift by a deck transformation.

\subsection{Twists and mirrors}
Every essential curve on $S_{0,5}$ bounds a disk with two marked points
on one side. Up to a change of marking its twist is a full twist of that
pair, represented by $R_i^{\pm2}$. It acts normally by $q^{\pm2}=\zeta^{\pm1}$
and fixes the mirror $p_i=H(r_i,p)=0$. Changes of marking are integral
unitary and $H(r_i,r_i)=1$. This proves Proposition~\ref{period}(i) and (ii) for all such curves,
including different isotopy classes separating the same pair of labels.

\section{Uniformization for five ordered points}\label{uniform}

In the coordinates of Section~\ref{periods}, let $\widetilde Q$ be the
connected cover of $Q$ corresponding to the kernel of the projective
monodromy of $E$, and let $\Gamma$ be its deck group. After fixing a marking at a base point, every path in
$\widetilde Q$ transports the projective marking independently of the
path to its endpoint. This defines the period map
$\mathcal P:\widetilde Q\to\Ball$. A projective change of the sphere
coordinate changes $\omega$ by a scalar under the induced identification
of curves. Indeed the denominator in the fractional linear substitution
occurs to the second power in both $dx$ and $y^2$.
Thus $\mathcal P$ is intrinsic and $\Gamma$-equivariant.

\begin{theorem}[Five-point uniformization]\label{five}
Complete $\widetilde Q$ over $\Qst$ by adjoining a fifth root of each local
separation parameter for a colliding pair, independently at two disjoint
collisions. The period map extends to a $\Gamma$-equivariant biholomorphism
from this completion onto $\Ball$.
\end{theorem}

\subsection{Relation with Deligne--Mostow}
Theorem~\ref{five} is the compact ordered case of the Deligne--Mostow
construction \cite[Theorem~3.11, Lemma~10.7 and \S10.8]{DM}. The
weights $\mu_j=2/5$ come from writing
$dx/y^2=\prod_j(x-a_j)^{-2/5}\,dx$ on a local sheet.
They sum to two. Each reciprocal $(1-\mu_i-\mu_j)^{-1}$ equals five,
which verifies their integrality condition. No subset has weight one.
Their stability condition requires the sum of weights at any one
position to be less than one \cite[\S4.1]{DM}. It permits exactly the
single and double points used in $\Qst$.

For comparison of conventions, Deligne and Mostow identify the character
part of the cohomology of a cyclic cover with cohomology on the punctured
sphere with coefficients in a rank-one local system
\cite[\S2.23, equations (2.23.1)--(2.23.3)]{DM}. Transport of structure
uses $(T^{-1})^*$, whose eigenvalue here is $\zeta^2$. For $T^*$ the
eigenvalue is $\zeta^{-2}$. The sign change in \eqref{pairing} replaces
their positive lines by our negative lines. See \cite[\S3.8 and
Proposition~3.9]{DM} for the monodromy cover and the local period map,
and \cite[Theorem~4.1 and Proposition~4.3]{GF} for the unordered
quintic~family.

We give the proof in these coordinates to identify the actual integral
normal to each collision disk. There are three issues. The quotient
allowing collisions must be compact, the periods must provide coordinates
both along and across the collision loci, and the resulting local maps
must cover the whole ball.

\subsection{Compactness of the parameter space}
A configuration in $\Qst$ has at least three distinct positions. Choose
three labels at distinct positions and normalize them to $0,1,\infty$
by a projective transformation. The other two positions are local
coordinates. These finitely many charts give a Hausdorff quotient. Indeed,
a divergent sequence in $\mathrm{PGL}_2(\C)$ has, after normalization
of representative matrices to norm one and passage to a subsequence,
a rank-one limit. An invertible limit would give convergence in the
projective group. Away from its kernel point
the transformations converge locally uniformly to a constant. If the initial configurations converge to a stable one, at least
three labels avoid that point in the limit. Their images would all
converge to the same value, contradicting stability of the second limit.
Thus two stable limits must be related by an invertible transformation.

Given a sequence in $\Qst$, pass to a subsequence for which the same
three labels have distinct positions, normalize these positions, and take
limits in $(\PP^1)^5$. The only possible instability is a triple. In a fixed
affine chart containing the limiting triple, translate one member to zero
and rescale by the inverse diameter of the triple. That diameter is positive
at every stage. At least two members have different limits after a further
subsequence, and the two remaining labels go to infinity. This proves
compactness. At a configuration with $k=1$ or $2$ collisions take a member
of each pair among the fixed labels. The separations $\delta_j$ are then
independent local coordinates transverse to the collision strata.

\subsection{Derivatives along the collision strata}
A stratum consists of the configurations with a fixed pattern of
coinciding labels. We include the case of five distinct values. Choose the chart on
the sphere so that all limiting positions are finite. Write them as $a_j$ with multiplicities
$k_j\in\{1,2\}$ and $\sum k_j=5$. On the normalization of the curve
$y^5=\prod(x-a_j)^{k_j}$ the form $dx/y^2$ has order $4-2k_j\ge0$
at each ramification point and is regular at infinity.
In the fan argument the meridian multipliers are now $q^{k_j}$, still
different from $1$. The same concatenation proof detects all periods by
differences of path integrals. These are holomorphic in the positions because one may compute each integral from the corresponding meridian integral
by division by $1-q^{k_j}$, and use fixed projected meridians locally.

Suppose the derivative of the projective period line vanishes along a
motion $\dot a_j$ in the stratum. For some scalar $c$, differentiating
on fixed projected paths and subtracting $c$ times the periods gives
a meromorphic differential with zero periods off the branch set,
\[
 \eta=\left(\sum_j\frac{2k_j\dot a_j}{5(x-a_j)}-c\right)\frac{dx}{y^2}.
\]
Indeed the differentiated differences vanish, so the meridian integrals
of $\eta$ are $(1-q^{k_j})d$ for a common $d$, and all closed lifts have
zero integral. This includes the small circles about the poles. A
single-valued primitive thus extends meromorphically, as the Laurent
expansions have no residue. Average it with the character $q$ and write
it $B(x)/y^2$ since multiplication by $y^2$ makes it invariant. In a local
coordinate $x-a_j=w^5$, the primitive has pole order at most $2k_j$.
Hence $B$ has no finite pole. At infinity $y$ has a simple pole on each
sheet and the primitive is regular, so $\deg B\le2$.
Comparison of the simple fractions in
\[
 d(B/y^2)=
 \left(B'(x)-\frac25 B(x)\sum_j\frac{k_j}{x-a_j}\right)\frac{dx}{y^2}
 =\eta
\]
gives $\dot a_j=-B(a_j)$. This is an infinitesimal projective change, since the vector fields on $\PP^1$
are the quadratic polynomial vector fields in an affine chart.
In a normalized chart three distinct fixed positions force $B=0$.
Thus the derivative is injective along every stratum, in particular on $Q$.

\subsection{Local covering near the collision set}
Adapt the fan so that each pair is consecutive with a common approach
to its disk. At two collisions use pairs $(1,2)$ and $(3,4)$ in this fan.
A circuit about a collision gives the square of the corresponding
half twist in \eqref{braid}, hence a reflection of order five
\cite[Proposition~9.2]{DM}. For two collisions the roots $r_1,r_3$
are orthogonal. Each reflection acts on its own normal line and fixes
the other normal line and the common orthogonal line. Thus the projective
images generate $(\Z/5)^k$ for $k$ collisions.

Here $\Z^k$ is the local fundamental group of the complement of the
collision divisors, with each generator going around one divisor.
The kernel on this local $\Z^k$ is therefore $5\Z^k$. Each component
of the covering above the complement of the divisors in the chart is
exactly the punctured chart $\delta_j=t_j^5$. Fill in the $t_j=0$ divisors.
This glues canonically since two defining functions for a labelled divisor
differ by a holomorphic unit, with a local fifth root. Over one sufficiently
small polydisk distinct components give disjoint completed charts.
This constructs a connected complex manifold $\widehat Q$ with quotient
$\Qst$ by $\Gamma$.

\subsection{Extension of the periods and the normal derivatives}
The local exponent of a vanishing period is $1-\mu_i-\mu_j$
\cite[\S9.6 and Propositions~9.10--9.12]{DM}. We compute the coefficient
as well, since nonvanishing is needed at a double collision.
Choose the initial sheet away from the collision disks. On the punctured
root chart the period vector itself is single valued, since each generator
makes five full twists and the initial sheet returns. Rescaling the segment
from $a$ to $a+\delta$ shows that the vanishing difference is, up to a
constant phase,
\[
    t\int_0^1 u^{-2/5}(1-u)^{-2/5} f(a+\delta u,\boldsymbol\delta)\,du,
                 \qquad \delta=t^5,
\]
where the other factors give a holomorphic nonzero $f$ near this pair.
At $t=0$ the coefficient is a nonzero value of $f$ times the positive
integral of $u^{-2/5}(1-u)^{-2/5}$ over $(0,1)$, up to phase. The same formula applies
independently in the second disk.

For a direct check of the other periods, the integral around a fixed
based meridian enclosing the whole pair is holomorphic across $\delta=0$,
since the path misses the disk. With the adapted fan this integral is
$(1-q)(w_i+q w_{i+1})$. The difference $w_{i+1}-w_i$ has just been shown
to extend. Since $1+q\ne0$, the two $w$'s extend and coincide along the
divisor. Their common value is the merged integral, with meridian
multiplier $q^2$. Unpaired meridians are treated on fixed paths.
The limiting line is still negative, since $\tfrac i2\int\omega\wedge
\bar\omega$ is bounded below on a fixed regular disk and $J$ is a fixed
negative multiple of $H$. The vanishing differences are coordinates normal to the intersection
of the mirrors, after division by a period nonzero at the limit.
Their derivatives in the root variables are diagonal and nonzero.
The tangential calculation supplies the other $2-k$ directions.
We have thus obtained a local biholomorphism $\widehat Q\to\Ball$.
In particular every added divisor maps into a root mirror.

\subsection{Global continuation and finite index}
The local inverses have a uniform positive radius in the invariant ball
metric. Indeed, shrink each embedded chart about a lift to a relatively
compact smaller chart, invariant under its finite local group at a collision.
Finitely many of the smaller images downstairs cover the compact space
$\Qst$. All other lifts are translates, and the smaller closures have
positive distance in the ball from the complements of the larger images.
Consequently paths lift by subdivision. A small metric ball is evenly
covered by lifting its radial paths from each preimage of its centre,
with uniqueness obtained by reversal. As $\Ball$ is simply connected,
$\widehat Q\to\Ball$ is a biholomorphism.

This proves Theorem~\ref{five}. The quotient map
$\widehat Q\to\Qst$ now gives $\varpi:\Ball\to\Qst$. Its restriction
over $Q$ is the original monodromy covering. Each added divisor lies
in a root mirror, so $\varpi^{-1}(\Qst\setminus Q)\subset\calH$.

It follows that $\Gamma$ acts cocompactly on $\Ball$. Since $U$ acts
properly and contains $\Gamma$, the index $[U:\Gamma]$ is finite. Indeed
a compact set meeting every $\Gamma$-orbit contains only finitely many
points of a given $U$-orbit and point stabilizers in $U$ are finite.
Thus $U$ is the cocompact arithmetic lattice in the stated integral model.
This proves Proposition~\ref{period}(iii).

\section{An arithmetic real plane avoiding the mirrors}\label{arith}

We prove Proposition~\ref{plane}. All data for the finite verification,
including the matrix entries, are in Appendix~\ref{certificate}.
The matrix $S$ and the eighteen isometries are those of \cite[\S1 and Appendix A]{Quintic}.

The calculation has two parts. First we find a compact set in the plane
meeting every orbit of a specified group $L$. Then we show that a mirror
meeting this compact set would have to occur in an explicit finite list,
and exclude every entry in that list.

\subsection{The involution}
The entries below lie in the ring $\OO$. We use the notation
$(a,b,c,d)=a+b\zeta+c\zeta^2+d\zeta^3$. Take
\[
 S=\begin{pmatrix}
 (-5,-2,-5,-4)&(1,0,0,-1)&1\\
 (1,0,0,-1)&(0,3,2,-1)&(2,0,2,1)\\
 1&(2,0,2,1)&(2,1,1,-2)
 \end{pmatrix},\qquad
 \tau x=\tfrac14D^{-1}\overline S\,\bar x .
\]
Multiplication gives $SD^{-1}\overline S=16D$, so $\tau^2=1$. Symmetry
of $S$ gives
\begin{equation}\label{bil}
          4h(\tau x,y)=x^tSy,\qquad h(\tau x,\tau y)=h(y,x).
\end{equation}
In particular $h$ is real on $V=\Fix(\tau)$. The decomposition
\[
 x=\frac{x+\tau x}{2}+i\,\frac{x-\tau x}{2i}
\]
writes $\C^3$ as $V\oplus iV$. The matrix of $h$ in a real basis of $V$
is also its matrix in the corresponding complex basis of $\C^3$.
Hence $V=\Fix(\tau)$ has the asserted signature. There is no requirement
that $\tau$ preserve $\OO^3$.

\subsection{Eighteen isometries}
For each of the matrices $M_i$ in the appendix we check
\[
 \overline M_i^{\,t}DM_i=D,\qquad M_i^tSM_i=S.
\]
Since $\lambda^{-1}=1+\lambda$, their inverses are integral. Equation
\eqref{bil} gives $M_i\tau=\tau M_i$. Let $L$ be their projective group.
Thus $L$ preserves $P$ and permutes the root mirrors. We next find a
compact set in $P$ meeting every $L$-orbit.

\subsection{Bounding a Dirichlet region}
Use the coordinate vectors $e_0,e_1,e_2$ and put
\[
 R(x)=4(x+\tau x),\quad p=R(\bar\zeta e_0),\quad n=-h(p,p),\quad
 u_j=nR(e_j)+h(p,R(e_j))p \quad(j=1,2).
\]
The factor four clears denominators. The tests in
Appendix~\ref{certificate} give $n>0$ and a positive Gram determinant
for $u_1,u_2$. Both vectors are orthogonal to $p$ by construction.
They form a basis of $V\cap p^\perp$. Each line in $P$ has a unique
representative $x=p+su_1+tu_2$ for real $s,t$, since the coefficient
of $p$ in a negative vector cannot vanish. These are affine coordinates
on the plane of representatives $h(p,x)=-n$.
Choose $w_i=\pm M_ip$ on the sheet of $p$. By the hyperboloid distance
formula \eqref{distance}, the inequality
$d_P([x],[p])\le d_P([x],[w_i])$ is equivalent to
$h(x,p)\ge h(x,w_i)$, since $p$ and $w_i$ have the same square.
It becomes
\[
 a_i s+b_i t\le c_i,\qquad
 (a_i,b_i,c_i)=(h(u_1,w_i),h(u_2,w_i),h(p,p)-h(p,w_i)).
\]
The Dirichlet region of $[p]$ consists of points at least as close
to $[p]$ as to any other point of the orbit $L[p]$. The eighteen
inequalities define a set containing this region. Every orbit meets it. Indeed choose a nearest point in $L[p]$
to a given point, which is possible by properness, and translate that
nearest point to $[p]$.

Here are the finite checks. All $c_i$ are positive. The normals numbered
$1,2,10$ span the dual plane and have a positive dependence, since their
three cyclic two-by-two determinants have the same strict sign.
If the region were unbounded, normalizing an unbounded sequence would
give a nonzero direction on which the three normals were all nonpositive.
Their positive dependence would force all three to vanish on it, contrary
to spanning. Thus the intersection is a bounded polygon with the origin
in its interior.
Of the $\binom{18}2$ pairs, precisely consecutive pairs, including $(1,18)$,
give intersections satisfying all eighteen inequalities. At each one the two exact inequalities are
\begin{equation}\label{bounds}
        h(x,x)<0,\qquad |x_0|^2+45h(x,x)<0.
\end{equation}
Both left sides are convex on this affine plane because the direction
space is positive definite for $h$. They remain negative throughout
the polygon. Its image is compact in $P$, proving~cocompactness.

\subsection{Reducing mirror avoidance to a finite set}
If a root mirror meets $P$, translate an intersection point into this polygon,
translating the root by the corresponding integral isometry. Suppose then
that $r\perp x$ for an $x$ satisfying \eqref{bounds}. Orthogonal projection
of $e_0$ to the positive space $x^\perp$ gives the vector
$e_0-xh(x,e_0)/h(x,x)$. Its inner product with $r$ is unchanged.
Cauchy--Schwarz in $x^\perp$ gives
\[
 \lambda^2 |r_0|^2=|h(r,e_0)|^2
 \le -\lambda+\frac{\lambda^2|x_0|^2}{-h(x,x)} .
\]
Using the root equation at both embeddings yields, for $j=1,2$,
\begin{equation}\label{box}
 |r_0|^2\le45,\quad |r_j|^2\le1+45\lambda,\qquad
 |r_0^\sigma|^2\le\lambda,\quad |r_j^\sigma|^2\le1 .
\end{equation}
To convert these bounds to integer bounds write a coordinate as
$y=\sum_{k=0}^4 b_k\zeta^k$, with $b_4=0$. The five Fourier values of
the coefficient vector are $\sum b_k,y,y^\sigma,\overline{y^\sigma},\bar y$.
Subtracting the inversion formula for $b_4$ from that for $b_k$ eliminates
the first value and gives
\[
 b_k=\tfrac25\Re\big((\zeta^{-k}-\zeta^{-4})y+
                  (\zeta^{-2k}-\zeta^{-8})y^\sigma\big).
\]
Hence each coefficient has absolute value at most
$\tfrac45(\sqrt{45}+1)<7$, so it suffices to search from $-6$ to $6$.

\subsection{The obstruction to intersection}
At a putative intersection take $x\in V$. Since $\tau x=x$, the two unit
vectors $r,\tau r$ belong to the positive definite space $x^\perp$.
By \eqref{bil} this forces
\[
                       |r^t S r|^2=16|h(\tau r,r)|^2\le16.
\]
There are $101$ choices of $r_0$ and $111$ choices for each other coordinate
satisfying \eqref{box}. For each $r_0$ and each possible value
$N=|r_1|^2$, take all $r_2$ of squared norm $1+\lambda|r_0|^2-N$. This
enumerates exactly $18\,820$ roots, counting the different multiples by roots of unity.
The minimum of $|r^tSr|^2$ on this list is
\[
               9-5\zeta^2-5\zeta^3=\frac{23+5\sqrt5}{2}>16.
\]
This contradicts the necessary inequality and proves Proposition~\ref{plane}.

\section{The surface group and its extension}\label{argument}
We now use both propositions of Section~\ref{inputs}. The plane supplies
the universal cover of the base. The period covering identifies the
action of its fundamental group with the projective action on fibre
cohomology.

\subsection{Choice of the base}
By Proposition~\ref{period}(iii), $L\cap\Gamma$ has finite index in $L$.
It therefore acts cocompactly on $P$. We first restrict to its subgroup
preserving the orientation of $P$, of index at most two. To remove torsion,
take the preimage of this subgroup in the integral unitary group and
intersect it with the kernel of reduction modulo $3$. This last kernel
has finite index because $\OO/3\OO$ is finite.

A nonidentity torsion matrix in the kernel would give one of prime order
$\ell$. Write this matrix as $I+3^a C$, where $a\ge1$ is maximal.
In its $\ell$-th power the term $\ell 3^a C$ has strictly lower
$3$-divisibility than all higher terms. For $\ell=3$ their divisibilities
are at least $2a+1$ and $3a$, both greater than $a+1$. Thus the kernel
is torsion-free. If a matrix in it had finite projective order, some
power would be a scalar unit of absolute value one in both embeddings.
Such units form a finite group by Section~\ref{places}. The matrix
itself would have finite order as well.

Let $\Delta$ be the projective image of the resulting subgroup. It acts
freely, since stabilizers are finite by proper discontinuity. Write
$h_B$ for the quotient metric on $B=P/\Delta$. This is a closed oriented
surface of curvature $-1$ and hence of genus $b\ge2$.
By Propositions~\ref{plane} and~\ref{period}(iii), $\varpi(P)\subset Q$.
Since $\Delta\subset\Gamma$, the restriction of $\varpi$ descends to
a smooth map $j:B\to Q$. The construction only requires a map to $Q$,
which need not be injective.

\subsection{The bundle and its order-five symmetry}
Fix the first three labels at $0,1,\infty$ and write the other two as $a,a'$.
Pull back along $j$ the family in $\PP^2$ given by
\begin{equation}\label{family}
 Y^5=XZ(X-Z)(X-aZ)(X-a'Z).
\end{equation}
The $Y$-derivative is nonzero away from $Y=0$. At $Y=0$ the binary form
has a simple zero. The fibre derivatives therefore have full rank and the
projection is a submersion. It is proper because the family is closed
in $B\times\PP^2$. Ehresmann's fibration theorem
\cite[Theorem~8.5.10]{Dun} gives a smooth bundle $\pi:M\to B$.
On each fibre the map $[X:Y:Z]\mapsto[X:Z]$ is defined everywhere,
since the equation excludes $[0:1:0]$. It is the cyclic branched cover
of Section~\ref{inputs}, written with one branch value at infinity.
The five labelled zeros of the binary form give five disjoint sections
on $Y=0$. In these coordinates
\begin{equation}\label{deck}
                 T[X:Y:Z]=[X:\zeta Y:Z].
\end{equation}
The formula is independent of the base point, so it defines the
diffeomorphism in Theorem~\ref{main}(i). In particular the group
extension for this bundle is \eqref{extension}.

\subsection{Comparing the two actions on periods}
Choose $o=[p]\in P$ with $p$ on the chosen sheet. Use the fibre at $\varpi(o)$
and the period marking specified by $o$ to identify $E$ with $\C^3$.
Identify $\pi_1(B)$ with $\Delta$
by the endpoint of the lift from $o$, writing a product of loops in traversal
order. If transport along a loop gives a homeomorphism $f$, use $[f^{-1}]$
as the monodromy, with ordinary composition of maps. Indeed, transport
along the first loop and then the second is $f_2\circ f_1$, whose
inverse is $f_1^{-1}\circ f_2^{-1}$. Thus we have homomorphisms
\[
 \rho_0:\Delta\to\PMod(S_{0,5}),\qquad
 \rho:\Delta\to\Mod(\Sigma_6).
\]
The latter is a lift of the former, with the ramification points forgotten.
Indeed an isotopy moving the branch values lifts on the complement and
extends over the ramification points. To see this in the family, pull it back to the parameter interval of
the isotopy. Off the branch tracks the covering has the same meridian
character throughout. The covering homotopy property gives the lifted
trivialization starting at the identity, which extends across the tracks
by total ramification.
Different lifts of an endpoint differ by a deck transformation.

Let $A_\gamma=(\rho(\gamma)^{-1})^*$ on $H^1(\Sigma_6;\C)$. The key identity is
\begin{equation}\label{identity}
 [A_\gamma|_E]=\Theta(\rho_0(\gamma))=\gamma\quad\text{in }\PU(h).
\end{equation}
In fact, if $\beta$ represents $\gamma$, the lift of $\beta$ to $P$ from $o$
ends at $\gamma o$. This same path lifts $j\circ\beta$ to the period covering. The unique
deck transformation taking its initial point to its endpoint is $\gamma$.
If $a$ is an initial cycle, its transported period is
$\int_{f_*a}\omega=\int_a f^*\omega$. Thus continuation records the
periods by pullback
$f^*=A_\gamma$. This gives \eqref{identity} and proves faithfulness of both
representations. There is no need to lift a homomorphism on all of $\PMod(S_{0,5})$
to $\Mod(\Sigma_6)$.

\Needspace{9\baselineskip}
\subsection{Excluding invariant curves}
\begin{lemma}\label{pa}
Every nonidentity element of either image is pseudo-Anosov.
\end{lemma}
\begin{proof}
Every nonidentity $\gamma\in\Delta$ is a hyperbolic translation on $P$,
since the action is free, orientation preserving and cocompact.
If $\rho_0(\gamma)$ were reducible, some positive power would preserve
an essential curve $c$. Here reducibility means preservation of a
nonempty finite collection of disjoint essential curves, up to isotopy.
The power then commutes with the Dehn twist $D_c$ by
$fD_cf^{-1}=D_{f(c)}$ \cite[Fact~3.7]{FM}.
By \eqref{identity}, $\gamma^k$ would preserve the fixed disk $H_r$ of
$\Theta(D_c)$, and therefore also the polar line $\C r$.

The mirror determines its polar line because its negative lines span
the complex plane $r^\perp$. We now compare this line with the
eigenlines of a translation. Take the sheet-preserving
real lift of $\gamma^k$ on $V$. The two endpoints of its translation axis are
null eigenlines with eigenvalues $e^\ell,e^{-\ell}$, where $\ell>0$ is
its translation length. Indeed, on the Lorentzian plane of the axis this
is the usual hyperbolic translation matrix with diagonal entries $\cosh\ell$
and off-diagonal entries $\sinh\ell$. The spacelike orthogonal line has
eigenvalue $1$. These eigenvalues are distinct even over $\C$.
The only positive eigenline is thus the complexification of the normal to the
axis. If it were $\C r$, the axis would lie in $P\cap H_r$, an impossibility.
Faithfulness excludes periodic elements, so Nielsen--Thurston classification
\cite[Ch.~13]{FM}, \cite[Theorem~3.4]{JT} proves the assertion
on the marked~sphere.

Lift an isotopy relative to the marked points to a pseudo-Anosov
representative, starting with the given lifted monodromy. Its two invariant
measured foliations lift with the same stretch factor. At a marked point
with $s$ prongs, the local map $w\mapsto w^5$ gives $5s$ prongs upstairs.
Even $s=1$ is therefore allowed after filling in the ramification points.
The lift represents a pseudo-Anosov class on the closed fibre.
Compare the prong argument in the proof of
\cite[Proposition~20]{KL} for branched covers of a torus.
\end{proof}

\subsection{Word length in the full mapping class group}
For a finitely generated group $H$, let $|g|_H$ denote the shortest
length of a word in a fixed finite symmetric generating set representing
$g$. Write $d_H(g,g')=|g^{-1}g'|_H$. A map $f$ between groups with
these metrics is a \emph{quasi-isometric embedding} if there are constants
$A\ge1$ and $B_0\ge0$ such~that
\[
 A^{-1}d(g,g')-B_0\le d(f(g),f(g'))\le A\,d(g,g')+B_0
\]
for all pairs. For a homomorphism it suffices to take $g'=1$.
\begin{lemma}\label{word}
The two monodromy representations are quasi-isometric embeddings.
\end{lemma}
\begin{proof}
Fix finite symmetric generating sets and a Euclidean norm on the full
cohomology $H^1(\Sigma_6;\C)$. Denote the corresponding operator norm
by $\|\cdot\|$. By cocompactness and \eqref{distance},
\[
 a|\gamma|_\Delta-b_0\le d_P(o,\gamma o),\qquad
 \cosh d_P(o,\gamma o)=|h(p,A_\gamma p)|\le C\|A_\gamma\|
\]
for constants $a>0$, $b_0,C$ independent of $\gamma$. For the equality,
\eqref{identity} says that $A_\gamma|_E$ and the real sheet-preserving
lift differ by a scalar. Both preserve $h$, hence the scalar has absolute
value one. The upper bound uses the restriction of the fixed norm to $E$.

For the lower bound choose $R$ so that every point of $P$ is at
distance at most $R$ from the orbit $\Delta o$ and subdivide
$[o,\gamma o]$ into segments of length at most one. Approximate the division
points by orbit points within $R$, keeping the endpoints. Each successive
increment lies in the finite set $\{g:d_P(o,go)\le 2R+1\}$. This bounds
$|\gamma|_\Delta$ by a constant times $d_P(o,\gamma o)+1$.

Choose $K>1$ bounding the operator norms on full cohomology of the inverse
pullbacks of all generators of $\Mod(\Sigma_6)$. Using $e^d\le 2\cosh d$ and submultiplicativity of the operator~norm~gives
\[
 a|\gamma|_\Delta-b_0-\log(2C)
 \le \log\|A_\gamma\|\le |\rho(\gamma)|_{\Mod(\Sigma_6)}\log K .
\]
This estimates length in the ambient group even if intermediate letters
move $E$. Conversely the maximum length of the images of the finitely
many generators of $\Delta$ gives a linear upper bound.

For the marked sphere choose unitary lifts of the projective images under $\Theta$ of the
generators of $\PMod(S_{0,5})$. Their products give the same estimate on
$E$, since scalar ambiguities again have modulus one. The pure group has
finite index in the full group, so its word metric is comparable with
the restriction of the ambient word metric. Indeed, tracking cosets along
a word and inserting a fixed representative and its inverse at each
step expresses any word ending in the pure group as a product of the
same number of elements of a fixed finite subset of the pure group.
\end{proof}

\subsection{Convex cocompactness and the extension}
Lemmas~\ref{pa} and~\ref{word} show that both images are purely
pseudo-Anosov and undistorted. They are finitely generated since $B$ is
compact. The main theorem of Bestvina, Bromberg, Kent and Leininger
\cite{BBKL} therefore gives convex cocompactness for both groups.

For perspective, one can also characterize convex cocompactness by the
action on the curve graph. Its vertices are isotopy classes of essential
simple closed curves, with disjointness giving the edges for the two
surfaces used here. The orbit map into this graph with its edge metric
must be a quasi-isometric embedding, and this condition suffices
\cite[Theorem~1.3]{Shadows}, \cite[pp.~2--3]{Ham}. Lemma~\ref{word}
estimates lengths in mapping class groups. It is the criterion in
\cite{BBKL} that allows us to use this estimate together with
Lemma~\ref{pa}.

To apply the extension theorem, identify $\Mod(\Sigma_6)$ with the
orientation-preserving subgroup of $\Out(\Pi_6)$ by the
Dehn--Nielsen--Baer theorem \cite[Theorem~8.1]{FM}. Here
$\Out(\Pi_6)$ is the quotient of the automorphism group $\Aut(\Pi_6)$
by inner automorphisms. The natural extension of $\rho(\Delta)$ is its
full preimage in $\Aut(\Pi_6)$.
With our loop convention the conjugation action of a lift of a base loop
is transport by the inverse homeomorphism in the outer group, as is seen by
sliding a fibre loop along the base loop. Thus conjugation sends $\pi_1(M)$ into the preimage of $\rho(\Delta)$ in
$\Aut(\Pi_6)$. Its kernel lies in $\Pi_6$ by faithfulness, and is trivial
since $\Pi_6$ has trivial centre. Every automorphism in that preimage
differs from conjugation by a lift of the prescribed base element by an
inner automorphism. These inner automorphisms are realized by the fibre
subgroup itself. This identifies $\pi_1(M)$ with the natural extension.

Hamenst\"adt's theorem \cite[p.~3, implication (2) $\Rightarrow$ (3)]{Ham}
applied to the closed fibre now proves Theorem~\ref{main}(iii).
The distinction between the two surfaces is important here. The kernel
of \eqref{extension} is the fundamental group of the closed genus-six
surface, and it is the convex cocompactness of $\rho(\Delta)$ that we
use in the last step.

\clearpage
\part[A negatively curved metric on the cyclic quintic surface bundle]
     {A negatively curved metric on the\\cyclic quintic surface bundle}\label{part2}

\section{Normalizing the periods on the bundle}\label{input}
We return to the surface $B=P/\Delta$ with its metric $h_B$ of curvature
$-1$. In Part~\ref{part1} we used the action of $\Delta$ on $P$. We now
use the position of each point of $P$ to choose a differential on the
corresponding fibre of \eqref{family}. The distinction between a period
\emph{line} and a period \emph{vector} matters here. The equation for the
second derivative holds for a particular choice of vector.

\subsection{The differential on a fibre}
Write $F_b=\pi^{-1}(b)$ for the fibre over a point $b$ of the base. Throughout this part $b$ denotes a base point. Fix a fibre $F$ and use the deck transformation $T$ of \eqref{deck}.
In a local projective coordinate $u$ with all five branch values finite,
the curve and its distinguished differential are
\[
 y^5=\prod_{j=1}^5(u-a_j),\qquad
 \omega=\frac{du}{y^2}, \qquad T^*\omega=q\omega,\quad q=\zeta^{-2}.
\]
A change of coordinate preserves the line of $\omega$. At $u-a_j=w^5$
one has $y=w$ times a unit, so $\omega$ has order two. At infinity
$y$ has a simple pole and $\omega$ is regular and nonzero. These five
double zeros account for the degree $2g-2=10$ of the canonical divisor.

In the flat marking of Section~\ref{periods}, the line of $[\omega]$
in $E$ is the point of $P$ over the given base parameter. The form
$J$ in \eqref{pairing} is parallel, because it is the integral pairing
on cohomology and transport preserves the orientation of the fibres.

\subsection{The choice of phase}
Let $V$ be the real three-space defining $P$. Identify $P$ with
one sheet of the hyperboloid $h(x,x)=-1$ in $V$. On a disk in $B$
choose a lift to this sheet and the flat period marking it specifies.
Multiply $\omega$ by the unique scalar for which the resulting vertical
differential $\alpha$ satisfies
\[
                              [\alpha]=x.
\]
The scalar is smooth, since it is the ratio of any corresponding nonzero
coordinates of $x$ and $[\omega]$.

On a connected overlap two lifts differ by a fixed element $\delta\in\Delta$.
This element has a unitary representative $U_\delta$ preserving $V$ and,
after a possible sign, the chosen sheet. The change of flat marking is
also constant and unitary. Its projectivization is the same element of
$\Delta$ by the period covering in Proposition~\ref{period}(iii). Thus the
two matrices differ by a constant scalar of modulus one. The two normalized
forms consequently differ by a \emph{constant phase}, since a holomorphic
one-form is determined by its cohomology class. Indeed, an exact
holomorphic one-form has a global holomorphic primitive, which is
constant on a closed connected fibre. In particular $|\alpha|^2$
is global, even though $\alpha$ itself may only be locally specified.

\subsection{The equation on cohomology}
Denote by $\GM$ the Gauss--Manin connection, that is, ordinary
differentiation in a flat marking of the fibre cohomology
\cite[p.~42]{Wr}. Equivalently, integrate the differential over a
transported cycle and differentiate the resulting number. For vector
fields $X,Y$ on the base and a local class $p$ put
\[
     (\GM^2p)(X,Y)=\GM_X(\GM_Yp)-\GM_{\nabla^B_XY}p ,
\]
where $\nabla^B$ is the Levi-Civita connection of the base. Constant
phases cause no extra derivative terms. A geodesic of squared speed $c$
on the hyperboloid has acceleration normal to it, hence proportional to
$x$. Differentiating $h(x,x)=-1$ twice gives $\ddot x=cx$. Polarization
therefore gives, since the connection on cohomology is flat and
$\nabla^B$ is torsion-free,
\begin{equation}\label{hessian}
          \GM^2p=h_B\otimes p,\qquad p=[\alpha].
\end{equation}
Also $h(x,\dot x)=0$ as a complex equality, since $h$ is real on $V$.
Thus $J(p,\GM_Xp)=0$. We shall see that this orthogonality already follows
from \eqref{hessian} on a closed base.

\subsection{Invariant cohomology of a fibre}
A second property of the family will let us take a global primitive
of a real one-form on each fibre. We claim that $H^1(F;\R)^{\langle T\rangle}=0$. Average a representative of
an invariant class. The resulting invariant closed form descends off the
ramification points to a closed form on the five-punctured sphere.
Five times the period around a puncture is the integral on a closed lift
bounding a ramification disk, hence vanishes. These meridians generate
the homology downstairs. All periods upstairs vanish since loops may be
moved off the ramification points.

\section{A metric criterion in terms of periods}\label{criterion}
The following formulation separates the differential geometry from the
particular realization of the period plane. Here and below a \emph{vertical} vector is tangent to a fibre, and a
vertical form is defined only on such vectors. A smooth family of Riemann
surfaces is understood to admit fibrewise holomorphic coordinates varying
smoothly with the real base parameters.

\begin{theorem}[Metric criterion]\label{abstract}
Let $\pi:M\to(B,h_B)$ be a smooth bundle of closed connected Riemann
surfaces of genus $g\ge2$ over a closed hyperbolic surface of curvature
$-1$. Suppose the following data are given.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A finite group $G$ acts smoothly over the identity of $B$, by
holomorphic automorphisms of the fibres, and $H^1(F;\R)^G=0$ on every fibre $F$.
\item On base disks there are smoothly varying holomorphic one-forms
$\alpha$ on the fibres, not identically zero on any fibre. On connected
overlaps they differ by constant phases. For a fixed character (a homomorphism)
$\chi:G\to S^1$ they satisfy $g_0^*\alpha=\chi(g_0)\alpha$ for $g_0\in G$.
\item The zeros form disjoint smooth sections locally over the base and
have locally constant orders $k_j\ge1$. For each zero $z$ the restriction
of $\chi$ to the stabilizer $G_z=\{g_0\in G:g_0z=z\}$ is nontrivial.
\item In flat cohomology coordinates $p=[\alpha]$ satisfies
$\GM^2p=h_B\otimes p$.
\end{enumerate}
Then $M$ admits a smooth $G$\textls[-10]{-invariant Riemannian metric with strictly
negative sectional curvature.}
\end{theorem}

In our bundle $G=\langle T\rangle$, $\chi(T)=\zeta^{-2}$, and the five
zeros have $k_j=2$ and stabilizer $G$. Section~\ref{input} verifies every
hypothesis. Thus Theorem~\ref{abstract} will prove
Theorem~\ref{main}(ii), including invariance under $T$.

\subsection{A consequence of the period equation}
To construct the cross term of the metric we need a primitive
of a two-form on each fibre. The integral of that two-form
must vanish. The next lemma gives exactly this solvability condition
and shows why a separate orthogonality hypothesis is unnecessary.

\begin{lemma}\label{orthog}
Under the hypotheses of Theorem~\ref{abstract}, $J(p,\GM_Xp)=0$ for every
base vector $X$, where $J(v,w)=\tfrac i2\int_F w\wedge\bar v$.
\end{lemma}
\begin{proof}
The complex one-form $\theta(X)=J(p,\GM_Xp)$ on $B$ is global because the
two phases cancel. Given a unit vector $X$, take the complete unit-speed
geodesic $\gamma$ perpendicular to $X$ at its initial point. Parallel
translate $X$ to $Y(s)$ along $\gamma$. Then
\[
 \GM_s(\GM_Yp)=(\GM^2p)(\dot\gamma,Y)=0,\qquad \GM_s^2p=p.
\]
Here we continue the local phases along the parameter line.
As $J$ is parallel, $f(s)=\theta_{\gamma(s)}(Y(s))$ satisfies $f''=f$.
It is bounded on the entire real line by compactness of the unit tangent
bundle. Hence $f=0$, in particular $\theta(X)=0$.
\end{proof}

The use of a perpendicular geodesic is essential to this argument. It
makes the derivative in the chosen direction parallel while the period
vector itself satisfies the second-order equation.

\subsection{Construction of the metric}
The primitives and simultaneous smoothing in Sections~\ref{prim}--\ref{caps}
adapt the construction in \cite[\S\S4--5]{Quintic}. We will solve
the equations for a general finite group $G$ satisfying the hypotheses
above. The curvature computation in Section~\ref{curv} leaves a bounded
term of undetermined sign in the vertical curvature. In
Section~\ref{conclusion} a single Poisson equation on each fibre will
allow us to dominate this term and the interaction with horizontal planes.

\section{Transport and primitives on the fibres}\label{prim}
Write $\V=\ker d\pi$ and let $d_F$ denote exterior differentiation on a
fibre. All forms in the primitive equations below are vertical forms.
We shall use full differentials only after restricting the bundle to a
base geodesic.

\subsection{Coordinates at the zeros and horizontal transport}
Write $n_j=k_j+1$. At a zero there is a smoothly varying holomorphic
coordinate $\xi$ with
\begin{equation}\label{zerocoord}
                              \alpha=d_F(\xi^{n_j}).
\end{equation}
Indeed a primitive based at the zero is $w^{n_j}a(w)$ in a holomorphic
coordinate $w$ centred there, with $a(0)\ne0$. Take a smooth local choice
of a holomorphic $n_j$-th root of $a$ and set $\xi=w\,a(w)^{1/n_j}$.
This is the usual local model for a zero of a holomorphic differential
\cite[\S1]{Wr}. Two such $\xi$'s differ by a
constant rotation, since the based primitives differ by a constant phase.
Likewise each group element carries such a coordinate to a constant
rotation of the corresponding coordinate at the image zero. Shrinking
the disks uniformly is possible by compactness. For the quintic $n_j=3$
and $\xi\circ T=\zeta\xi$, as follows from the derivative of $T$ at the
ramification point.

A horizontal complement is a smooth subbundle $\Hor$ with
$TM=\V\oplus\Hor$. For $X\in T_bB$ there is a unique horizontal lift
$\widetilde X$ at each point of the fibre over $b$, characterized by
$d\pi(\widetilde X)=X$. Near a zero choose the lift by holding $\xi$
fixed. The rotations above are constant, so this rule agrees on overlaps. Extend the
local horizontal lifts by a partition of unity and average the lifts over
$G$. This preserves the specified rule on the inner disks. No integrability
of $\Hor$ is required.

\subsection{Differentiation along a geodesic}
Transport by $\Hor$ along an affinely parametrized geodesic $\gamma$,
with $X=\dot\gamma$ and $c=h_B(X,X)$. Dots denote derivatives after
pullback to the initial fibre. Thus a dot differentiates a family
of forms on a single fixed smooth surface. These derivatives commute with $d_F$ and the group
action. On classes they are Gauss--Manin derivatives, since transported
cycles represent the locally constant homology classes. Consequently
\begin{equation}\label{two}
       [\ddot\alpha]=c[\alpha],\qquad
       \int_F\dot\alpha\wedge\bar\alpha=0 .
\end{equation}
The second equality is Lemma~\ref{orthog}. On the fixed disks both
$\dot\alpha$ and $\ddot\alpha$ vanish as forms.

\subsection{Solving a Poisson equation with parameters}
We use the following fact twice, first for the cross term of the metric
and then for its vertical correction. Our sign convention for the
Laplacian is $\Delta=\diver\grad$, so its spectrum is nonpositive.
Write $d\mu_{m'}$ for the area form of a fibre metric $m'$.

\begin{lemma}\label{poisson}
For any smooth family of fibre metrics $m'$ and smooth zero-mean data
$r$, the fibrewise equation
\[
        \Delta_{m'}u=r,\qquad \int_F u\,d\mu_{m'}=0,\qquad
        \Delta_{m'}=\diver_{m'}\grad_{m'}
\]
has a unique solution of mean zero, depending smoothly on the base.
\end{lemma}
\begin{proof}
On a single connected fibre this is the Poisson theorem
\cite[Theorem~1]{Don}, with the opposite sign for the Laplacian.
In a local trivialization let $P_b$ take the mean in the metric on $F_b$,
viewed as a constant function. For each nonnegative integer $s$,
write $H^s$ for the Sobolev space of functions with square-integrable
weak derivatives through order $s$, using a fixed background metric. The operators
$\Delta_{m'_b}+P_b:H^{s+2}(F)\to H^s(F)$ are isomorphisms. Indeed, the Laplacian is elliptic and self-adjoint
with kernel the constants. Its image is the mean-zero subspace by
elliptic regularity and the Fredholm alternative, and $P_b$ acts as
the identity on constants \cite[\S\S3 and 4.3]{Don}. They vary smoothly in operator
norm on these fixed Sobolev spaces, hence so do their inverses. Letting
$s$ increase and applying Sobolev embedding gives the assertion.
Uniqueness gives compatibility on overlaps and with symmetries.
\end{proof}

\subsection{Three equations on each fibre}
The function $f_X$ below corrects the second derivative of the form
itself. The one-form $A_X$ will supply the cross term between a vertical
vector and $\widetilde X$. The function $\phi_X$ will supply the
remaining term quadratic in $X$. All three are determined here up to
the choices of auxiliary metric and cutoffs in the proof.

\begin{lemma}\label{primitive}
Put $\beta=\dot\alpha$. There exist a complex function $f_X$ of
character $\chi$, a $G$-invariant real one-form $A_X$ and a $G$-invariant
real function $\phi_X$ satisfying
\begin{align}
 d_F f_X &=\ddot\alpha-c\alpha, \label{f}\\
 d_F A_X &=\rpart(\beta\wedge\bar\alpha), \label{A}\\
 d_F\phi_X&=\dot A_X-\rpart(f_X\bar\alpha). \label{phi}
\end{align}
Here $\dot A_X$ differentiates $A_{\dot\gamma(s)}$ in transport.
The solutions may be chosen smoothly so that $A_X$ is linear in $X$
and both $f_X$ and $\phi_X$ are quadratic in $X$. The functions $f_X$ change by the phase of
$\alpha$, while $A_X,\phi_X$ are global. On smaller zero disks, with
$n=n_j$, they satisfy
\begin{equation}\label{disk}
           f_X=-c\xi^n,\qquad A_X=0,\qquad
           \phi_X=\tfrac c2|\xi|^{2n}+C_{j,X},
\end{equation}
where $C_{j,X}$ is constant in the fibre variable on that disk.
\end{lemma}

\begin{proof}
The right side of \eqref{f} has a primitive by \eqref{two}. Project a primitive
onto the character by averaging $g_0^*$ with weights
$\overline{\chi(g_0)}/|G|$. This gives the unique primitive of character
$\chi$, since no nonzero constant has this character. The character is
nontrivial by hypothesis (iii). There is at least one zero, since an
everywhere nonzero form would give a flat metric on a surface of genus
at least two, contrary to Gauss--Bonnet \cite[Theorem~4.1.1]{Loh}. At a zero
$z$ choose $g_0\in G_z$ with $\chi(g_0)\ne1$. Then
$f_X(z)=\chi(g_0)f_X(z)$, so $f_X(z)=0$. On the disk, \eqref{f} reduces to $d_F f_X=-c\,d_F(\xi^n)$.
Its value at the centre therefore gives $f_X=-c\xi^n$.

For \eqref{A} choose an auxiliary $G$-invariant smooth metric $m'$ on the
fibres. Write the right side as $r_X\,d\mu_{m'}$. Its integral is zero by
\eqref{two}. Use Lemma~\ref{poisson} to solve $\Delta_{m'}u_X=r_X$ with mean
zero, and set $A^0_X=\star d_Fu_X$ with the
Hodge star satisfying $d_F\star d_Fu=(\Delta_{m'}u)d\mu_{m'}$.
The solution and $A_X^0$ are invariant under $G$ by uniqueness and the invariance of the metric and of the right side. Their dependence on $X$ is linear. On the zero disks $A^0_X$ is closed. Take its
primitive $a_{j,X}$ there by radial integration from the centre. Subtract
$d_F(\eta_j a_{j,X})$ on each disk, using a radial cutoff supported in
the disk and equal to one on a smaller disk. The resulting $A_X$ vanishes
there and still solves \eqref{A}. All choices can be made equivariantly
since the disks are related by rotations. The construction is independent
of the phase of $\alpha$.

Differentiate \eqref{A} along $\gamma$. Since $\beta\wedge\bar\beta$
and $\alpha\wedge\bar\alpha$ are purely imaginary,
\[
 d_F\dot A_X=\rpart(\ddot\alpha\wedge\bar\alpha)
             =d_F\rpart(f_X\bar\alpha).
\]
Thus the right side of \eqref{phi} is closed. It is $G$-invariant and
independent of the phase. Its class belongs to $H^1(F;\R)^G$, hence vanishes by
Theorem~\ref{abstract}(i). Choose the primitive
of mean zero for $m'$. Near a zero its differential is
$c\,\rpart(\xi^n d_F\bar\xi^n)$, giving \eqref{disk}.

Primitives of exact one-forms vary smoothly by local path integration
and the indicated normalizations. In a local base frame the first
transport derivative is linear in $X$. The second derivative and
$\dot A_X$ are quadratic, since the acceleration in coordinates is
$-\Gamma^i_{jk}X^jX^k$. All solution operators above are linear in their
right sides. This proves the claimed polynomial dependence. Uniqueness of the
character primitive shows that multiplying $\alpha$ by a constant phase
multiplies $f_X$ by the same phase. The other two equations and their
normalizations are unchanged.
\end{proof}

\section{The tensor along a base geodesic}\label{normal}
We can now define the part of the metric responsible for the sign of
the mixed curvatures. For $v$ vertical and $\widetilde X$ the chosen
horizontal lift, define a real symmetric tensor by polarization of
\begin{equation}\label{G0}
 G_0(v+\widetilde X,v+\widetilde X)
       =|\alpha(v)|^2+2A_X(v)+2\phi_X .
\end{equation}
By Lemma~\ref{primitive} this is smooth and $G$-invariant on $M$.
We do not require positivity of $G_0$. Its vertical restriction
$m_0=|\alpha|^2$ is flat away from the zeros and degenerates at the zeros.
By a regular point we mean a point where $\alpha$ does not vanish.
For real one-forms write $\theta\odot\eta=(\theta\otimes\eta+\eta\otimes\theta)/2$.

\begin{proposition}\label{normalform}
Over a sufficiently short affinely parametrized base geodesic $\gamma(s)$
of squared speed $c$, every regular point has a neighbourhood in the
pullback bundle with a complex fibre coordinate $z$ and a real function
$\ell$ such that
\begin{equation}\label{moving}
     d_Fz=\alpha,\qquad
     G_0=|dz|^2+2\,d\ell\odot ds+c|z|^2\,ds^2.
\end{equation}
The differentials on the right are full differentials on this
three-dimensional pullback.
\end{proposition}
\begin{proof}
Use transport coordinates $(s,y)$ in which the lift of $\dot\gamma$ holds
$y$ fixed. On a simply connected regular patch take a primitive $z(s,y)$
of $\alpha$ in the fibre variables. It is a local coordinate, since
$\alpha$ is holomorphic and nonzero there. By \eqref{f},
$d_F(\ddot z-cz-f_X)=0$, so the expression in parentheses depends
only on $s$. Denote it by $a(s)$. Solve $u''-cu=-a(s)$ and replace $z$ by
$z+u(s)$. Its fibre differential is unchanged and the new function
satisfies
\[
                              \ddot z-cz=f_X .
\]
Next $d_F\rpart(\dot z\,d_F\bar z)=\rpart(\beta\wedge\bar\alpha)$,
so \eqref{A} gives $A_X=\rpart(\dot z\,d_F\bar z)+d_F\ell$ locally.
Substitution in \eqref{phi} gives
\begin{align*}
 d_F\phi_X
 &=\rpart\big((\ddot z-f_X)d_F\bar z+\dot z\,d_F\dot{\bar z}\big)
       +d_F\dot\ell\\
 &=d_F\left(\tfrac12|\dot z|^2+\dot\ell+\tfrac c2|z|^2\right).
\end{align*}
We may absorb the remaining function of $s$ into $\dot\ell$ by adding
a primitive in $s$ to $\ell$. Now use $dz=d_Fz+\dot z\,ds$ and
$d\ell=d_F\ell+\dot\ell\,ds$ in \eqref{G0}. This gives \eqref{moving}.
\end{proof}

\paragraph{Why the moving origin matters.}
The origin of a local flat coordinate varies along the geodesic. Inserting
$|z|^2ds^2$ directly in different charts would make the tensor depend on
that choice. The global definition \eqref{G0} resolves this ambiguity.
Once we change coordinates from $(s,y)$ to $(s,z)$, all partial derivatives
in $s$ used in the curvature calculation hold $z$ fixed. In these coordinates
the term $2\,d\ell\odot ds$ contributes third derivatives of $\ell$ that
cancel. The leading mixed term that remains is $-\tfrac12\Hess_z(c|z|^2)$.
We verify this for the ambient curvature in Section~\ref{curv}.

\section{Smoothing the cone metrics and the potential}\label{caps}

In a zero disk put $n=k_j+1$, $r=|\xi|^n$ and $\theta=\arg\xi$.
For $r>0$ the vertical metric and the horizontal potential in
\eqref{disk} are
\[
          m_0=dr^2+n^2 r^2\,d\theta^2,\qquad
          \phi_X=c\,r^2/2+C_{j,X}.
\]
A circle of radius $r$ has circumference $2\pi nr$, so the cone angle
is $2\pi n$ \cite[Definition~1.5]{Wr}. Here $\Hor$ fixes $\xi$ and $A_X=0$.
We smooth the two displayed expressions together, retaining a uniform
positive lower bound for the Hessian of the potential.

\subsection{A smooth disk of nonpositive curvature}
Choose $a>0$ sufficiently small. In this section $F$ denotes the radial profile of the
new metric. Take a smooth function $F$ on $[0,\infty)$
with $F(0)=0$, $F'(0)=1$, and
\[
 F''(\rho)>0\ (0<\rho<a),\qquad F''(\rho)=0\ (\rho\ge a),
 \qquad F'(a)=n .
\]
For example let $F''$ be a positive constant times $\rho$ times a smooth
cutoff equal to one near zero, positive for $\rho<a$ and zero for $\rho\ge a$.
Normalize $F''$ to have integral $n-1$. Thus $F''(\rho)=\nu\rho$ near zero with $\nu>0$. Put
\[
 d=a-F(a)/n>0,\qquad m=d\rho^2+F(\rho)^2\,d\theta^2 .
\]
Here $F(a)<na$ because $F'$ increases from $1$ to $n$. For
$\rho\ge a$ one has $F(\rho)=n(\rho-d)$, so the old metric is recovered
by $r=\rho-d$. Use $\rho=|\xi|^n+d$ on a collar of the matching circle
and outside it. Extend $\rho$ inwards as a strictly increasing smooth
function of $|\xi|$, linear near zero with $\rho(0)=0$. To see this,
prescribe the positive derivative at the two ends of the remaining
interval. Make those end intervals short and take the derivative small
elsewhere, then add a positive interior bump to obtain the required
integral. The construction is uniform on the zero disks of a given order.

Near zero $F(\rho)=\rho+\nu\rho^3/6$. Put $x=\rho\cos\theta$ and
$y=\rho\sin\theta$. The difference from the Euclidean metric is
\[
    (F^2-\rho^2)d\theta^2
      =\frac{F^2-\rho^2}{\rho^4}(x\,dy-y\,dx)^2 .
\]
The coefficient on the right is smooth in $\rho^2$, so the metric
extends smoothly across the centre. For $\rho>0$ the only nonzero Christoffel symbols up to symmetry are
$\Gamma^\rho_{\theta\theta}=-FF'$ and
$\Gamma^\theta_{\rho\theta}=F'/F$. The Gaussian curvature $K=-F''/F$ extends with
value $-\nu$ at the centre. We call the replacement disk $\rho<a$ a \emph{cap}. Its curvature
is negative inside and zero at and beyond the matching circle.

\subsection{The radial potential}
Define $\Phi$ by
\[
       \Phi'(\rho)=F(\rho)/n,\qquad
       \Phi(\rho)=\tfrac12(\rho-d)^2\quad(\rho\ge a).
\]
It is smooth in $\rho^2$ at zero. In the orthonormal frame $\partial_\rho,F^{-1}\partial_\theta$
the radial and angular Hessian eigenvalues are $\Phi''$ and $\Phi' F'/F$, respectively. Both equal
$F'/n$, so
\begin{equation}\label{HessPhi}
                   \Hess_m\Phi=(F'/n)m\ \ge\ n^{-1}m .
\end{equation}
In \eqref{G0} replace $m_0$ by $m$ and $\phi_X$ by $c\Phi+C_{j,X}$ on
these disks. Since $\Phi=r^2/2$ for $\rho\ge a$, the replacements agree with the
original tensors to all orders at the matching circle.
Rotational invariance gives a global smooth $G$-invariant tensor $G_*$
with vertical metric $m$. Define $\Lambda=F'/n$ in the caps and $1$
outside. Thus $\Lambda\ge\Lambda_0:=1/(\max_j n_j)$. For the quintic,
$\Lambda_0=1/3$.

\section{The metric and its curvature tensor}\label{curv}
Extend $m$ to $TM$ by making it zero on $\Hor$. For a smooth
$G$-invariant function $\psi$ on $M$ put
\begin{equation}\label{metric}
       G_t=t^2\pi^*h_B+G_*+
                       (e^{2\psi/t^2}-1)m .
\end{equation}
We will fix $\psi$ before choosing $t$. Take a local $m$-orthonormal
vertical frame $e_1,e_2$ and a local $h_B$-orthonormal frame $X_1,X_2$.
Write $H_\mu=\widetilde X_\mu$ and $E_\mu=t^{-1}H_\mu$ for $\mu=1,2$.
In the frame $(e_1,e_2,E_1,E_2)$ the Gram matrix of $G_t$ tends uniformly
to the identity. Indeed its diagonal blocks are $e^{2\psi/t^2}I$ and
$I+O(t^{-2})$, and the off-diagonal blocks are $O(t^{-1})$. Hence $G_t$ is positive definite for large $t$.
This frame need not be orthonormal for $G_t$.

Let $\nabla$ be the Levi-Civita connection of $G_t$. We use the conventions
\[
 R(U,W)Z=\nabla_U\nabla_W Z-\nabla_W\nabla_U Z-\nabla_{[U,W]}Z,
 \qquad
 \cR_t(U\wedge W,Y\wedge Z)=G_t(R(U,W)Z,Y).
\]
A round sphere has positive curvature with these conventions.
The sectional curvature of a two-plane spanned by $U,W$ has the sign
of $\cR_t(U\wedge W,U\wedge W)$. Decompose the bivector space in the order
\begin{equation}\label{basis}
     e_1\wedge e_2,\qquad (e_i\wedge E_\mu)_{i,\mu=1,2},\qquad E_1\wedge E_2.
\end{equation}

\begin{proposition}\label{block}
For fixed $\psi$, the matrix of $t^2\cR_t$ in \eqref{basis} is
\begin{equation}\label{curvature}
 \begin{pmatrix}
 A_t&0&z_0\\
 0&\mathcal B&0\\
 z_0&0&-1
 \end{pmatrix}+O(t^{-1}),\qquad
 A_t=t^2K+2\psi K-\Delta_m \psi+b_0 .
\end{equation}
Here $b_0,z_0$ and the symmetric mixed block $\mathcal B$ are bounded
and independent of $\psi$. In the mixed block identify $e_i\wedge E_\mu$
with the $(i,\mu)$ matrix unit. For $v,X\in\R^2$ one has
\begin{equation}\label{rankone}
       \mathcal B(v\otimes X,v\otimes X)=-\Lambda |v|^2|X|^2 .
\end{equation}
The error in \eqref{curvature} is measured entry by entry. Its
constant may depend on $\psi$ but is uniform over all points and choices
of the two orthonormal frames.
\end{proposition}

To prove Proposition~\ref{block}, it is useful to count the horizontal
arguments. Each replacement of $H_\mu$ by $E_\mu$ introduces a factor
$t^{-1}$. Thus for three vertical arguments and one horizontal argument,
a bounded entry in the unscaled frame would give only $O(t)$
in \eqref{curvature}. We must show that these unscaled entries are
$O(t^{-2})$. The exact form of \eqref{moving} gives that cancellation.

\subsection{The ambient calculation}
Choose a product chart $(y^1,y^2,s^1,s^2)$, the $s^\mu$ being normal
coordinates for $h_B$ at the base point. Write $g$ for the coefficients of
$G_t$ in this unscaled chart. The only growing part of $g$ is the
horizontal block $t^2 h_B$. Its first derivatives vanish at the point.
The vertical block is $m+O(t^{-2})$ and the cross terms are bounded.
Eliminating the vertical block therefore leaves a horizontal matrix
$t^2h_B+O(1)$. Inverting the blocks gives, with $i,j$ vertical and
$\mu,\nu$ base indices,
\[
 g^{ij}=m^{ij}+O(t^{-2}),\qquad
 g^{i\mu}=O(t^{-2}),\qquad
 g^{\mu\nu}=t^{-2}h_B^{\mu\nu}+O(t^{-4}).
\]

Write $\Gamma_{abc}=(\partial_a g_{bc}+\partial_b g_{ac}-\partial_c g_{ab})/2$
for the Christoffel symbols of the first kind. Repeated contraction
indices are summed over all four coordinates. With $g_{bc,ad}=\partial_a
\partial_d g_{bc}$, the coordinate identity for our convention is
\begin{align}
 \cR_t(\partial_a\wedge\partial_b,\partial_c\wedge\partial_d)
 &=\tfrac12(g_{bc,ad}+g_{ad,bc}-g_{bd,ac}-g_{ac,bd})\notag\\
 &\quad +g^{pq}(\Gamma_{adp}\Gamma_{bcq}
                       -\Gamma_{acp}\Gamma_{bdq}).\label{coords}
\end{align}
For example the second derivative terms come from
$\partial_a\Gamma_{bdc}-\partial_b\Gamma_{adc}$. Differentiating the
metric in the lowering of the last index combines with the connection
terms to give the two products in \eqref{coords}.

The second derivatives of $t^2 h_B$ occur only in the purely horizontal
entry, giving $-t^2+O(1)$ there on unscaled orthonormal base lifts.
Replacing coordinate lifts by $H_\mu$ changes this entry by $O(1)$,
since each new summand has a vertical slot. All entries with a vertical
slot have expansions in nonnegative powers of $t^{-2}$, with constant term
obtained from $G_*$ and inverse contractions through $m^{-1}$ only.
Indeed, for fixed $\psi$ the last term in \eqref{metric} is $O(t^{-2})$
with its first two derivatives. In particular all these constant terms are
independent of $\psi$.

For slots involving just one base direction, let $s$ be arclength along
the corresponding base geodesic. We may use fibre coordinates chosen
over this geodesic and extend them smoothly transversely. On the base use the coordinates obtained by following unit normal
geodesics from points of the given geodesic. These are Fermi coordinates.
Along the central geodesic the coordinate fields are orthonormal and
parallel in its direction, and the normal coordinate lines are geodesics.
Thus the first derivatives of $h_B$ vanish there. Terms contracting through the extra base direction
are $O(t^{-2})$. Thus the leading ambient terms for the indicated slots
are computed on the pullback to the geodesic. This argument makes no
assumption that the pullback is totally~geodesic.

\subsection{Mixed entries and entries with three vertical arguments}
In \eqref{coords} the mixed numerator is
\begin{align}
 \cR_t(\partial_i\wedge\partial_s,\partial_j\wedge\partial_s)
   &=\tfrac12(g_{sj,is}+g_{is,sj}-g_{ss,ij}-g_{ij,ss})\notag\\
   &\quad+g^{pq}(\Gamma_{isp}\Gamma_{sjq}
                      -\Gamma_{ijp}\Gamma_{ssq}).\label{mixed}
\end{align}
On a regular flat patch use $y^1,y^2$ equal to the real and imaginary
parts of $z$ in \eqref{moving}. With $c=1$, the entries up to $O(t^{-2})$
are
\[
 g_{ij}=\delta_{ij},\qquad g_{is}=\ell_i,\qquad
 g_{ss}=t^2+2\ell_s+|z|^2 .
\]
Here $\ell$ is expressed in the new coordinates. For vertical $k$ the constant term of $\Gamma_{isk}$ is
$\tfrac12(\ell_{ki}-\ell_{ik})=0$. The constant term of $\Gamma_{ijk}$
vanishes because the vertical coefficients are constant. The remaining
constant term in \eqref{mixed} is
\[
          \tfrac12\big(\ell_{jis}+\ell_{isj}
                   -2\ell_{sij}-\partial_{ij}|z|^2\big)=-\delta_{ij}.
\]
Similarly the term of order one of
$\cR_t(\partial_i\wedge\partial_j,\partial_k\wedge\partial_s)$
reduces to $\tfrac12\partial_k(\partial_j g_{is}-\partial_i g_{js})=0$.
The actual lift holding the transport coordinate fixed may differ from
$\partial_s$ at fixed $z$ by a vertical vector. Substitution adds terms with three or four vertical arguments.
Their constant terms vanish by the calculation just made and the flatness of $m$. This proves the claimed limits for the
chosen lifts on the flat part.

On a cap use fibre coordinates independent of $s$ in the fixed $\xi$
chart. Up to $O(t^{-2})$ the coefficients $g_{is}$ vanish, $g_{ij}=m_{ij}$ is
stationary, and the only fibre-dependent part of $g_{ss}$ is $2\Phi$.
For vertical $k$ we now have $\Gamma_{isk}=0$ and
$\Gamma_{ssk}=-\partial_k\Phi$ at order one. Thus \eqref{mixed} has limit
\[
       -\partial_{ij}\Phi+\Gamma^k_{ij}(m)\partial_k\Phi
            =-(\Hess_m\Phi)_{ij}=-\Lambda m_{ij}.
\]
For three vertical arguments the constant term vanishes by stationarity
and the absence of cross terms. This calculation also applies at the centre in smooth
Cartesian coordinates. At the matching circle the formulas agree by
smoothness. Varying the unit base direction and using homogeneity proves
\eqref{rankone}. We have proved on all of $M$ that
\begin{equation}\label{cancel}
      \cR_t(e_i\wedge e_j,e_k\wedge H_\mu)=O(t^{-2}).
\end{equation}

\subsection{The vertical entry and the scaling}
The intrinsic metric of a fibre is $m_t=e^{2\psi/t^2}m$. The surface
conformal change formula \cite[Lemma~2.1]{KS} gives its Gaussian curvature
$K_{m_t}=e^{-2\psi/t^2}(K-t^{-2}\Delta_m \psi)$.
The intrinsic numerator in the fixed $m$-orthonormal frame is therefore
\begin{equation}\label{vertical}
 e^{2\psi/t^2}(K-t^{-2}\Delta_m \psi)
     =K+t^{-2}(2\psi K-\Delta_m \psi)+O(t^{-4}).
\end{equation}
The extra factor comes from the squared $m_t$-area $e^{4\psi/t^2}$ of the
fixed frame.

For the extrinsic terms take $N_\mu=H_\mu-\operatorname{proj}^{G_t}_{\V}H_\mu$.
The subtracted projection is $m_t^{-1}A_{X_\mu}$, so its leading term
is independent of $\psi$. The normal Gram matrix is $t^2I+O(1)$.
Let $\sff(v,w)$ be the $G_t$-normal component of $\nabla_vw$ for
vector fields tangent to the fibre. Write
\[
 G_t(\sff(e_i,e_j),N_\mu)=s_{ij\mu}+O(t^{-2}).
\]
These expansions follow from the first-kind symbols with two vertical
inputs. The base summand contributes zero to them, and the leading terms
$s_{ij\mu}$ are independent of $\psi$. With our convention the Gauss equation
\cite[Theorem~8.4]{Lee} adds
$|\sff(e_1,e_2)|^2-\langle\sff(e_1,e_1),\sff(e_2,e_2)\rangle$
to \eqref{vertical}, using $G_t$ in both terms. The inverse normal
Gram matrix is $t^{-2}I+O(t^{-4})$, so the correction is
\[
       t^{-2}b_0+O(t^{-4}),\qquad
       b_0=\sum_{\mu=1}^2(s_{12\mu}^2-s_{11\mu}s_{22\mu}).
\]

Finally an entry with $k$ horizontal slots acquires a factor $t^{2-k}$
in the scaled curvature matrix. For $k=1$ use \eqref{cancel}, and for
$k=3$ use boundedness, obtaining $O(t^{-1})$ in both cases. For $k=2$
the remaining entry is the constant term $z_0$ of
$\cR_t(e_1\wedge e_2,H_1\wedge H_2)$. For $k=4$ the limit is $-1$.
The expansions in \eqref{coords} are smooth in the frames and point
after the displayed leading terms are removed. Compactness makes the
estimates uniform. This proves Proposition~\ref{block}.\qed

\section{Strict negativity on every two-plane}\label{conclusion}

To pass from the rank-one calculation to all sectional curvatures we use
two algebraic identities. The first is the algebraic Bianchi identity for the
curvature tensor \cite[Proposition~7.4]{Lee}. The second is the
relation $\sigma\wedge\sigma=0$ for a \emph{simple} bivector, one of
the form $\sigma=U\wedge W$. Only simple bivectors enter the definition
of sectional curvature.

\begin{lemma}\label{algebra}
Write a bivector in the basis \eqref{basis} as
\[
 \sigma=u\,e_1\wedge e_2+
        \sum_{i,\mu}L_{i\mu}\,e_i\wedge E_\mu+w\,E_1\wedge E_2 ,
        \qquad L\in M_2(\R).
\]
If $\sigma$ is simple, then
\begin{equation}\label{Q}
 t^2\cR_t(\sigma,\sigma)
  = A_t u^2-\Lambda |L|^2-w^2+3z_0uw
       + O(t^{-1})(u^2+|L|^2+w^2),
\end{equation}
where $|L|^2=\sum_{i,\mu}L_{i\mu}^2$.
\end{lemma}

\begin{proof}
By \eqref{rankone} the quadratic form
$\mathcal B(L,L)+\Lambda |L|^2$ vanishes on rank-one matrices. Taking
matrices supported on one row or column eliminates all squares and
all products sharing a row or column. Testing the matrix of all ones
then leaves a multiple $d_0\det L$. In particular
\[
     \mathcal B_{11,22}=\tfrac12 d_0,\qquad
     \mathcal B_{12,21}=-\tfrac12 d_0.
\]
Here paired indices denote the mixed basis vectors, with the vertical
index first. Apply the first Bianchi identity to $e_1,e_2,E_2$ and pair
with $E_1$. Multiplying by $t^2$ and taking the limit gives
\[
             z_0-\mathcal B_{11,22}+\mathcal B_{12,21}=0 .
\]
Hence $d_0=z_0$. The exterior square of $\sigma$ is
\[
 \sigma\wedge\sigma
   =2(uw-\det L)\,e_1\wedge e_2\wedge E_1\wedge E_2.
\]
It vanishes for a simple bivector. Thus $z_0\det L$ from the mixed block
adds to $2z_0uw$ from the corner entries of \eqref{curvature}, giving
\eqref{Q}. The calculation is valid in any basis, irrespective of its
orthogonality for $G_t$.
\end{proof}

\subsection{Choosing the vertical correction}
The term $3z_0uw$ in \eqref{Q} has no prescribed sign. We use half of
the horizontal term $-w^2$ to absorb it. The remaining cost is a
multiple of $u^2$, as the following inequality shows.
\begin{equation}\label{cross}
             3|z_0uw|\le\tfrac12 w^2+\tfrac92 z_0^2u^2 .
\end{equation}
The point of the conformal correction is to make the coefficient of
$u^2$ sufficiently negative even where the uncorrected fibre is flat.

For $F_b=\pi^{-1}(b)$ let $\bar K_b$ denote the average Gaussian curvature
of its smoothed metric $m$. Gauss--Bonnet \cite[Theorem~4.1.1]{Loh} gives
\[
       \bar K_b=\frac{2\pi(2-2g)}{\operatorname{Area}_m(F_b)}<0 .
\]
Fix a constant $C>0$ satisfying
$C>1+\|b_0\|_\infty+\tfrac92\|z_0\|_\infty^2$.
This is possible before choosing $\psi$ by Proposition~\ref{block}.
On each fibre solve
\begin{equation}\label{PDE}
 \Delta_m \psi=C\left(1-\frac K{\bar K_b}\right),
             \qquad\int_{F_b}\psi\,d\mu_m=0.
\end{equation}
The integral of $K/\bar K_b$ is exactly the area of $F_b$, so the
right side has zero integral. Lemma~\ref{poisson} gives a smooth global
function $\psi$, invariant by
uniqueness under every element of $G$.

\subsection{The uniform estimate}
Since $K\le0$, equation \eqref{PDE} gives the uniform estimate
\[
 A_t=\left(t^2+2\psi+\frac C{\bar K_b}\right)K-C+b_0\le -C+b_0
\]
as soon as $t^2\ge 2\|\psi\|_\infty+C\sup_b|\bar K_b|^{-1}$.
In particular the same estimate holds on the flat region, the caps and
the seam. For the quintic the equation is simply
\[
      \Delta_m \psi=C\left(1+\frac{\operatorname{Area}_m(F_b)}{20\pi}K\right).
\]
By \eqref{Q} and \eqref{cross}, for a simple
bivector normalized by $u^2+|L|^2+w^2=1$ we obtain
\[
          t^2\cR_t(\sigma,\sigma)
           \le -u^2-\Lambda_0|L|^2-\tfrac12 w^2+O(t^{-1}) .
\]
Choose $t$ so large that the absolute value of the error is less than
$\tfrac12\min\{\Lambda_0,\tfrac12\}$ and $G_t$ is positive definite.
Every two-plane has a nonzero simple representative, which we may
rescale to satisfy the stated normalization. Its sectional curvature
has strictly negative numerator and positive denominator. This proves
Theorem~\ref{abstract}. Applying it to the data in Section~\ref{input}
proves Theorem~\ref{main}(ii) and completes the proof of
Theorem~\ref{main}.\qed

\section{The role of the hypotheses}
\subsection{The geometry encoded by the periods}
Equation \eqref{hessian} has a useful converse interpretation. By
Lemma~\ref{orthog}, the derivative of $J(p,p)$ in direction $X$ is
$2\rpart J(p,\GM_Xp)=0$. The value is positive because the integral
$\tfrac i2\int_F\alpha\wedge\bar\alpha$ is positive for a nonzero
holomorphic form. Scale it to one on each connected component. Differentiating $J(p,\GM_Yp)=0$ gives
\[
         J(\GM_Xp,\GM_Yp)=-h_B(X,Y).
\]
Thus on the universal cover, with a parallel choice of phase, the real
span of $p$ and $\GM p(TB)$ is a Lorentzian three-space for $-J$.
It is parallel, since
$\GM_X(\GM_Yp)=\GM_{\nabla^B_XY}p+h_B(X,Y)p$. In a flat trivialization $p$
therefore maps into a fixed real hyperboloid and is a local isometry
for its induced metric. Completeness makes it an isometry onto one
sheet. Indeed, a geodesic of the sheet from the image of a fixed point
lifts for its full length by completeness. Uniqueness of geodesics in
the hyperboloid and the simply connected hyperbolic base cover gives
injectivity as well. Thus the metric criterion recovers the real plane
from the differential equation alone.

\subsection{What the symmetry supplies}
There are two distinct exactness requirements. At the zeros the primitive
in \eqref{f} must have one common value, which we normalize to zero. This
also follows from \eqref{hessian} in relative cohomology $H^1(F,Z;\C)$,
where $Z$ is the zero set. Relative periods include integrals along
paths with endpoints in $Z$ \cite[pp.~11--12]{Wr}. Under the relative version
of the equation, all integrals of $\ddot\alpha-c\alpha$
between zeros then vanish in transport. The stabilizer condition obtains
the same conclusion from the absolute period equation. Separately,
$H^1(F;\R)^G=0$ forces every period of the invariant closed form
in \eqref{phi} to vanish. In the quintic family these two facts come
respectively from total ramification at the zeros and from the topology
of the quotient sphere.

\clearpage
\appendix
\addtocontents{toc}{\protect\addvspace{.65em}}
\makeatletter
\def\toclevel@section{-1}
\def\toclevel@appendix{-1}
\def\toclevel@subsection{0}
\makeatother
\section{Exact verification of the plane}\label{certificate}
The verification uses integer arithmetic in $\OO=\Z[\zeta]$.
It checks the involution, the isometries and the compact polygon of
Section~\ref{arith}, then tests all possible roots in \eqref{box}.
The code below requires only the Python~3 standard library.

\subsection{Reading the calculation}
Concatenate the three code blocks below in order, preserving
indentation. Save the result as \texttt{quintic\_plane\_check.py}
and run it with \texttt{python3 quintic\_plane\_check.py}.
Each row of \texttt{ROWS} is one three-by-three matrix in row-major order
with four integers per entry. In the computation an extra coefficient of
$\zeta^4$ is retained, always reduced to zero by subtracting a multiple of
$1+\zeta+\zeta^2+\zeta^3+\zeta^4$. Multiplication is cyclic convolution
followed by this reduction. A real element $(a,0,c,c)$ has value
$(2a-c-c\sqrt5)/2$. Comparing squares when the two terms have opposite
signs decides its sign exactly. No test uses a decimal approximation.

The program checks $\tau^2=1$ on a basis, tests both forms on every pair of
basis vectors and checks the spanning triple of normals. For the walls
$as+bt=c$ and $a's+b't=c'$ the cross product of $(a,b,c)$ and $(a',b',c')$
is $(A,B,C)$. For $C\ne0$ the intersection is $(-A/C,-B/C)$.
Multiplication by $C$ gives the vector $Cp-Au_1-Bu_2$ used to test
\eqref{bounds}. In the root search we include one extra layer in the
coefficient box. The following are checks on the computation.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Value\\\midrule
Positive spanning triple & $1,2,10$\\
Feasible pairs & $(i,i+1)$ for $1\le i<18$, and $(1,18)$\\
Largest $|x_0|^2/(-h(x,x))$ at a vertex & $44.430355\ldots$ at $(8,9)$\\
Number of roots & $18\,820$\\
Minimum of $|r^tSr|^2$ and multiplicity & $(9,0,-5,-5)$, attained $120$ times\\
\bottomrule
\end{tabular}
\end{center}
For example, one minimizing root in the four-coefficient notation is
\[
      r=\big((-3,-4,-2,0),\ (-1,-3,-3,-1),\ (0,1,1,0)\big)^t.
\]

\subsection{How the search is organized}
The first block defines arithmetic in $\OO$. The second records the
matrices $M_i$ and constructs the inequalities of the polygon.
The third continues the function \texttt{polygon} and then checks
mirror avoidance. It stores possible second and third coordinates in
lists indexed by their squared absolute values. Once $r_0$ and $|r_1|^2$
are fixed, the root equation determines the index of the list containing
$r_2$. This procedure tests every possibility without rounding.

The number printed for the largest vertex ratio is only for orientation.
The actual comparison with $45$ is made by cross multiplication.
Similarly, the minimum in the last row of the table denotes the exact
element $9-5\zeta^2-5\zeta^3$, which is compared with $16$ in the
specified real~embedding.

\clearpage
\subsection{Cyclotomic arithmetic}
{\codefont
\begin{verbatim}
#!/usr/bin/env python3
"""Exact checks for the arithmetic plane in the cyclic quintic construction.
Run with Python 3. Decimal outputs have no role in the decisions.
The matrices are from the cyclic quintic manuscript of 12 December 2026.
"""

from collections import Counter, defaultdict
from functools import lru_cache
from itertools import combinations, product
from math import sqrt

def check(condition, message):
    if not condition:
        raise ArithmeticError(message)

class Cy(tuple):
    """Five coefficients of a polynomial in zeta, reduced by 1+z+...+z^4."""

    def __new__(cls, data):
        a = [data] if isinstance(data, int) else list(data)
        a += [0] * (5 - len(a))
        check(len(a) == 5, "Too many coefficients")
        return tuple.__new__(cls, (t - a[4] for t in a))

    def __add__(x, y):
        return Cy(t + v for t, v in zip(x, Cy(y)))

    __radd__ = __add__

    def __neg__(x):
        return Cy(-t for t in x)

    def __sub__(x, y):
        return x + (-Cy(y))

    def __rsub__(x, y):
        return Cy(y) + (-x)

    @lru_cache(maxsize=20000)
    def __mul__(x, y):
        if isinstance(y, int):
            return Cy(y*t for t in x)
        # Convolve on Z/5 first, then quotient by the cyclotomic relation.
        w = [0] * 5
        for i, t in enumerate(x):
            for j, v in enumerate(y):
                w[(i+j) % 5] += t*v
        return Cy(w)

    __rmul__ = __mul__

    def aut(x, k):
        """Apply zeta -> zeta^k."""
        y = [0] * 5
        for j, t in enumerate(x):
            y[(k*j) % 5] = t
        return Cy(y)

    def bar(x):
        return x.aut(4)

    def abs2(x):
        return x * x.bar()

    def sign(x):
        """Exact sign of (2a-c-c*sqrt(5))/2 in the specified real embedding."""
        a, b, c, d, e = x
        check(b == e == 0 and c == d, "Sign requested for a nonreal element")
        h = 2*a - c
        if c == h == 0:
            return 0
        if h >= 0 and c < 0:
            return 1
        if h <= 0 and c > 0:
            return -1
        return (1 if h*h > 5*c*c else -1) * (1 if h > 0 else -1)

    def decimal(x):
        x.sign()
        return x[0] - x[2]*(1+sqrt(5))/2
\end{verbatim}
}

\clearpage
\subsection{The eighteen matrices and the sides of the polygon}
{\codefont
\begin{verbatim}
Z = Cy([0, 1])
LAM = Z + Z.bar()
D = [-LAM, Cy(1), Cy(1)]
D_INV = [-1-LAM, Cy(1), Cy(1)]
S = [
    [Cy([-5,-2,-5,-4]), Cy([1,0,0,-1]), Cy(1)],
    [Cy([1,0,0,-1]), Cy([0,3,2,-1]), Cy([2,0,2,1])],
    [Cy(1), Cy([2,0,2,1]), Cy([2,1,1,-2])],
]
ROWS = [list(map(int, line.split())) for line in """
0 2 4 3 -1 -1 0 1 1 4 5 3 -2 -1 0 1 0 -1 -1 0 -1 0 2 2 -1 -1 0 1 -1 -1 -1 0 -1 -1 1 1
-4 3 11 9 -3 0 4 4 -5 -16 -17 -7 -7 -7 0 4 -3 -4 -1 2 3 -4 -11 -8 1 0 0 -1 0 0 0 0 0 1 2 1
-3 13 26 18 -10 3 20 18 -1 11 20 13 -11 -7 5 10 -13 -14 -2 7 -7 -4 5 8 5 3 -4 -5 6 6 0 -4 3 1 -4 -5
-2 5 12 9 -5 2 12 11 -2 -1 1 2 -5 -4 1 3 -6 -7 -1 3 -2 -2 -1 0 4 2 -2 -4 5 5 -1 -4 1 2 1 0
-7 3 15 13 -9 0 14 14 -4 -13 -14 -6 -5 -7 -2 2 -6 -8 -4 1 2 -1 -4 -4 8 6 -3 -7 10 9 -1 -6 0 5 9 6
2 2 -1 -2 0 2 4 3 0 2 3 2 0 1 1 1 -1 -1 -1 0 0 -1 -1 0 -2 -2 -1 1 1 0 -2 -2 0 -1 -2 -2
12 8 -7 -12 5 6 1 -3 0 17 28 17 -4 2 8 7 -2 -1 2 3 -4 -13 -14 -6 -8 -8 1 6 -3 -4 -2 1 3 -7 -15 -11
16 8 -14 -19 14 9 -8 -14 1 22 34 20 -5 4 15 13 -5 1 11 10 -6 -18 -20 -9 -10 -7 4 9 -8 -7 2 6 2 -9 -17 -11
16 13 -5 -13 -5 12 28 21 4 -4 -13 -10 -7 -2 10 11 -1 -14 -21 -12 0 6 10 6 -8 -7 1 5 3 -4 -12 -9 -2 1 6 5
9 2 -12 -13 13 7 -10 -14 3 9 10 5 -4 4 12 10 -7 1 12 11 -3 -7 -6 -2 -3 0 4 5 -4 -2 4 5 -1 -3 -4 -2
7 5 -4 -7 -1 6 12 8 2 -4 -10 -8 -5 -1 5 6 -1 -7 -10 -6 0 5 9 6 0 1 2 2 0 -2 -2 -1 1 2 2 1
-7 2 15 14 -12 -6 10 14 -4 1 8 8 4 -4 -13 -10 8 1 -10 -11 2 -2 -7 -6 -4 -5 -3 1 -4 -7 -5 -1 -2 -3 -1 1
10 3 -10 -12 2 11 14 7 3 -10 -21 -15 -5 0 9 9 -2 -8 -9 -4 -1 9 15 10 5 8 4 -1 -3 -1 3 3 5 5 -1 -4
8 5 -5 -8 2 5 6 3 1 13 19 11 -5 -2 4 5 -1 -3 -3 -1 -1 -9 -12 -6 5 7 5 0 -1 0 2 2 -4 -2 4 5
-8 8 27 22 -15 -6 14 18 -4 12 26 19 3 -6 -14 -11 6 1 -9 -10 1 -7 -13 -9 -13 -14 -1 7 -12 -18 -9 2 -11 -9 2 8
7 3 -6 -8 0 11 18 11 0 -1 -2 -2 -1 0 3 3 -1 -4 -6 -3 0 0 0 0 6 10 5 -1 -7 -4 4 7 1 1 0 -1
-4 8 20 15 -8 -3 9 11 -1 13 22 14 0 -4 -5 -3 1 -1 -4 -3 -1 -4 -5 -2 -11 -11 0 6 -9 -13 -7 1 -10 -7 4 8
-3 5 13 10 -4 3 12 10 -5 -12 -12 -5 -3 -3 -2 0 -2 -3 -2 0 1 0 -2 -2 -7 -8 -1 4 -8 -9 -3 3 2 -2 -7 -6
""".strip().splitlines()]

def act(m, v):
    return [sum(a*b for a, b in zip(row, v)) for row in m]

def h(v, w):
    return sum(a.bar()*b*c for a, b, c in zip(v, w, D))

def bilinear(v, w):
    return sum(a*b for a, b in zip(v, act(S, w)))

def tau4(v):
    return [a*b.bar() for a, b in zip(D_INV, act(S, v))]

def combine(*args):
    return [sum(a*vec[i] for a, vec in args) for i in range(3)]

def real(v):
    return combine((4, v), (1, tau4(v)))

def cross(x, y):
    return tuple(x[i]*y[j] - y[i]*x[j] for i, j in [(1, 2), (2, 0), (0, 1)])

def polygon():
    e = [[Cy(int(i == j)) for j in range(3)] for i in range(3)]
    check(all(tau4(tau4(v)) == combine((16, v)) for v in e), "Involution")
    p = real(combine((Z.bar(), e[0])))
    n = -h(p, p)
    check(n.sign() == 1, "Base point")
    u, v = [combine((n, real(a)), (h(p, real(a)), p)) for a in e[1:]]
    check((h(u, u)*h(v, v) - h(u, v).abs2()).sign() == 1, "Gram determinant")
    check(h(u, p) == h(v, p) == Cy(0), "Orthogonality")
    check(all(tau4(y) == combine((4, y)) for y in (u, v, p)), "Reality")

    walls = []
    check(len(ROWS) == 18, "Number of matrices")
    for index, row in enumerate(ROWS, 1):
        check(len(row) == 36, f"Matrix {index} has the wrong size")
        m = [[Cy(row[i+j:i+j+4]) for j in (0, 4, 8)] for i in (0, 12, 24)]
        for b, c in product(e, repeat=2):
            check(h(act(m, b), act(m, c)) == h(b, c), f"Matrix {index}, h")
            check(bilinear(act(m, b), act(m, c)) == bilinear(b, c), f"Matrix {index}, S")
        for b in e:
            check(tau4(act(m, b)) == act(m, tau4(b)), f"Matrix {index}, tau")
        w = act(m, p)
        if h(w, p).sign() == 1:
            w = combine((-1, w))
        check(h(w, p).sign() == -1, "Sheet")
        a, b, c = h(u, w), h(v, w), -n-h(p, w)
        check(c.sign() == 1, "Strict interior")
        walls.append((a, b, c))
\end{verbatim}
}

\clearpage
\subsection{The polygon and the enumeration of roots}
{\codefont
\begin{verbatim}
    for triple in combinations(range(18), 3):
        cycle = zip(triple, triple[1:]+triple[:1])
        if abs(sum(cross(walls[i], walls[j])[2].sign() for i, j in cycle)) == 3:
            print("Positive spanning triple", [i+1 for i in triple])
            break
    else:
        raise ArithmeticError("No positive spanning triple")

    vertices = []
    maximum = None
    # The homogeneous coordinates (A,B,C) represent (-A/C, -B/C).
    for i, j in combinations(range(18), 2):
        A, B, C = cross(walls[i], walls[j])
        if not C.sign():
            continue
        if any(C.sign()*(a*A + b*B + c*C).sign() < 0 for a, b, c in walls):
            continue
        x = combine((C, p), (-A, u), (-B, v))
        N, R = -h(x, x), x[0].abs2()
        check(N.sign() == 1 and (45*N-R).sign() == 1, "Vertex bounds")
        vertices.append((i+1, j+1))
        if maximum is None or (R*maximum[1] - N*maximum[0]).sign() > 0:
            maximum = R, N, (i+1, j+1)
    expected = [(i, i+1) for i in range(1,18)] + [(1, 18)]
    check(vertices == sorted(expected), "Feasible pairs")
    R, N, pair = maximum
    print("Feasible pairs", vertices)
    print("Largest vertex ratio at", pair, "approximately", R.decimal()/N.decimal())

def roots():
    # The coefficient bound is strictly below 7.
    # Include the boundary at 7 as an extra check.
    X = []
    Y = defaultdict(list)
    for co in product(range(-7, 8), repeat=4):
        a = Cy(co)
        N, Nb = a.abs2(), a.aut(2).abs2()
        if (Nb-LAM).sign() <= 0 and (N-45).sign() <= 0:
            X.append(a)
        if (Nb-1).sign() <= 0 and (N-1-45*LAM).sign() <= 0:
            Y[N].append(a)
    print("Choices for coordinate 0 and each remaining coordinate", len(X), sum(map(len, Y.values())))
    count = Counter()
    best = None
    for x in X:
        rest = 1 + LAM*x.abs2()
        for ny, ys in Y.items():
            nz = rest - ny
            if nz not in Y:
                continue
            for y, z in product(ys, Y[nz]):
                r = (x, y, z)
                check(h(r, r) == Cy(1), "Non-root")
                k = bilinear(r, r).abs2()
                check((k-16).sign() > 0, f"Possible mirror intersection at {r}")
                count[k] += 1
                if best is None or (k-best).sign() < 0:
                    best = k
                    witness = r
    check(sum(count.values()) == 18820, "Root count")
    check(best == Cy([9, 0, -5, -5]), "Minimum")
    print("Number of roots", sum(count.values()))
    print("Minimum in the power basis", best[:4], "approximately", best.decimal())
    print("Multiplicity", count[best])
    print("A minimizing root", tuple(a[:4] for a in witness))

if __name__ == "__main__":
    polygon()
    roots()
    print("PASS")
\end{verbatim}
}

\clearpage
\begingroup
\small

\section*{Declaration of AI use}

The authors used ChatGPT (OpenAI) in the course of this research,
including in the development of the mathematical constructions and
proofs, computational verification, identification of relevant
literature, and preparation of the manuscript. The authors take
full responsibility for the mathematical content of this paper.

\endgroup
\end{document}